\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[a4paper,margin=1.1in]{geometry}
\usepackage{booktabs}
\usepackage{enumitem}
\usepackage[colorlinks=true,linkcolor=black,citecolor=black,urlcolor=black]{hyperref}
\setlist{leftmargin=2.2em}
\allowdisplaybreaks[2]
\numberwithin{equation}{section}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\HH}{\mathbb{H}}
\newcommand{\re}{\operatorname{Re}}
\newcommand{\im}{\operatorname{Im}}

\newcommand{\Res}{\operatorname{Res}}

\newcommand{\fF}{\mathfrak{F}}

\newcommand{\cS}{\mathcal{S}}

\title[A two-variable family containing the fifth-order mock theta functions, III]{A two-variable family containing the fifth-order mock theta functions, III: the other side of the real axis}
\author{Mario Klingemann}
\address{Munich, Germany}
\date{30 December 2026 (version 2)}

\begin{document}

\begin{abstract}
The state integrals of Faddeev's quantum dilogarithm that describe the family $F(z;q)=\sum_{n\ge0}z^nq^{n(n+1)/2}(-q;q)_n$ of the first two parts are holomorphic across the positive real axis in $x$, $q=e^{2\pi ix}$, while the $q$-series stop at the unit circle. We determine what the integrals are below the axis. At the fixed point of the inversion, the remainder in the transformation law of the fifth-order mock theta functions $\varphi_0$, $\varphi_1$ is a pair of state integrals with a kernel; we show that on both sides of the axis it is the period integral of a pair of unary theta functions of the weight $\frac32$. Above the axis this gives the shadow of the pair; below the axis the continued law has exactly one solution, one half of a pair of false theta functions of the Poincar\'e sphere, the Eichler integral of the same theta pair. The same mechanism gives the pair $\chi_0$, $\chi_1$ (where the result is due to Costin, Dunne and Saraeb) and, through the formulas of the family, a table of all ten fifth-order functions below the axis, for which Watson's relations hold. For general $z$ and for every member of the two-variable family, each state integral below the axis is computed in closed form: a Rogers--Ramanujan sum with a Jacobi variable, times series in the dual nome, times Mordell integrals whose second argument is a Jacobi variable, plus explicit series; and the integral with the kernel is a combination of two integrals without it. For $|q|>1$ there is no function of $z$ with the functional equation of $F$, so for general $z$ the object on the other side is the matrix of state integrals. An identity met on the way, between a Rogers--Ramanujan sum with a pole and the false theta functions, is proved by a Bailey pair.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

\subsection{The question}
The first two parts of this series \cite{I,II} study the family
\[
F(z;q)=\sum_{n\ge0}z^n\,q^{n(n+1)/2}\,(-q;q)_n,\qquad\fF(z,y;q)=\sum_{n\ge0}z^n\,q^{n(n+1)/2}\,(y;q)_n,
\]
which contains Ramanujan's fifth-order mock theta functions $\psi_1=F(1;q)$, $\psi_0=qF(q;q)$ and, at $y=-q^{1/2}$, the functions $\varphi_0$, $\varphi_1$. With $q=e^{2\pi ix}$ and $z=e^{2\pi ia}$, the family is described by a matrix of state integrals of Faddeev's quantum dilogarithm: integrals $I(u)$ without a kernel and integrals $J(u)$ with a kernel. One feature of these integrals is used in \cite{II} for the cocycles of the modular group and not followed further there: they are holomorphic in $x$ not only on the upper half-plane but on the plane cut along $(-\infty,0]$ \cite[Proposition 4.2, Lemma 9.1]{II}. The $q$-series are defined for $|q|<1$ only. This paper asks what the state integrals are below the real axis, where $|q|>1$, and what this says about the mock theta functions.

That a mock theta function has a partner on the other side of the unit circle, and that the partner is a false theta function, is known in several forms. Lawrence and Zagier \cite{LZ} identified the false theta functions of the Poincar\'e sphere as Eichler integrals of theta functions of the weight $\frac32$ and noted a link with the fifth order. Hikami \cite{H} evaluated the series of $\chi_0$, $\chi_1$ outside the disc. Rhoades \cite{Rh} and Cheng, Chun, Ferrari, Gukov and Harrison \cite{CCFGH} constructed, for the order $3$ and for mock modular forms given by Rademacher sums, one series that is the mock form above the axis and the Eichler integral of its shadow below. Costin, Dunne, Gruen and Gukov \cite{CDGG} (for the order $3$) and Costin, Dunne and Saraeb \cite{CDS2} (for the orders $5$, $7$, $11$) take the transformation law itself across: below the axis the law of a distinguished vector of mock theta functions has exactly one solution, an explicit vector of false theta functions; Adams, Costin, Dunne, Gukov and \"Oner \cite{ACDGO} explain why, at the order $5$, this works for the pair $(\chi_0,\chi_1)$ and not for the other pairs. The shadows of the fifth-order functions other than $\chi_0,\chi_1$ are in Zwegers' thesis \cite{Zw}.

\subsection{Results}
\emph{The fixed point} (Sections \ref{sec:setting}--\ref{sec:eichler}). By \cite[Theorem 11.2]{II} the pair $\widetilde\Phi=(r^{-1/120}\varphi_0(r),r^{-49/120}\varphi_1(r))$, $r=e^{\pi i\tau}$, satisfies $\widetilde\Phi(\tau)=(-i\tau)^{-1/2}\cS\,\widetilde\Phi(-1/\tau)+N(\tau)$, where $N$ is a pair of kernel integrals of Faddeev's function. We prove (Theorem \ref{thm:period}) that on the whole cut plane
\[
N(\tau)=\kappa_0\int_0^{i\infty}\hat g(z)\,(z+\tau)^{-1/2}\,dz,
\]
the period integral of an explicit pair $\hat g$ of unary theta functions of the weight $\frac32$. Above the axis this identifies the shadow of the pair (Corollary \ref{cor:B}; this is Zwegers' result, obtained here from the integrals). Below the axis the continued law has exactly one solution (Proposition \ref{prop:X}; the argument is that of \cite{CDS2}), and it is the Eichler integral of the same differential from the point $-\tau$ (Corollary \ref{cor:A}):
\[
\varphi_0(r)\ \text{becomes}\ \tfrac12\,A(-1/r),\qquad\varphi_1(r)\ \text{becomes}\ -\tfrac12\,B(-1/r),
\]
with the false theta functions $A$, $B$ of the Poincar\'e sphere. So one function, a state integral, is the period function of the mock pair above the axis and of the false pair below it.

\emph{The principle, and all ten functions} (Sections \ref{sec:principle}--\ref{sec:ten}). The mechanism is stated once (Proposition \ref{prop:principle}): if the remainder of a law of the weight $\frac12$ is a period integral of a theta vector of the weight $\frac32$, the unique solution below the axis is the Eichler integral of the same differential. The kernel integrals of the type $y=-q$, which carry $\psi_0,\psi_1,f_0,f_1$, are such a period integral in the variable $4x$ (Lemma \ref{lem:M4x}), and so is the remainder of the law of $\chi_0,\chi_1$ (Theorem \ref{thm:chi}; the result below the axis is that of \cite{CDS2}). For the pairs that have no law of their own we take the formulas of \cite[Theorem 2.6]{I}, whose kernel integrals continue, as the definition below the axis; Theorem \ref{thm:ten} shows that the result is again the Eichler integral that belongs to the kernel integral, and that Watson's relations between the ten functions hold below the axis. Table \ref{tab:ten} lists the ten functions below the axis; Remark \ref{rem:status} says which entries are continuations and which are definitions.

\emph{The family} (Sections \ref{sec:below}--\ref{sec:meaning}). For general $z$ and $y$ we compute every entry of the matrix of state integrals below the axis (Theorem \ref{thm:below}): for instance, for $y=-q$,
\[
J(a/b)=b\,\Bigl\{N_Q(1/z)\,\bigl[r_0\,\mu(a)+C(a)\,\mu(a-\tfrac12)+E(a)\bigr]+r_0\,\mathcal Q_0(a)+C(a)\,\mathcal Q_1(a)\Bigr\},
\]
where $N_Q(v)=\sum_jQ^{j^2}v^j/(Q;Q)_j$ is the Rogers--Ramanujan sum with a Jacobi variable in the nome $Q=1/q$, $\mu(c)=\int_\R e^{-\pi ixs^2+2\pi cs}/(1+e^{2\pi s})\,ds$ is a Mordell integral with the Jacobi variable as its second argument, and the other terms are explicit series in $Q$ and in the dual nome. Below the axis the kernel integral is a combination of two state integrals with explicit coefficients (Corollary \ref{cor:EF}), which has no counterpart above the axis. For $|q|>1$ there is no function of $z$ with the functional equation of $F(z;q)$ \cite[Lemma 6.6]{II}; so for general $z$ the object below the axis is the matrix; functions we know at the classical points only (Remark \ref{rem:noF}). At a classical point, that one Mordell integral drops out of the continued formula is an identity of $q$-series, \eqref{eq:star}; Section \ref{sec:identity} proves it, by a Bailey pair.

\subsection{What is new}
Not new are: the uniqueness below the axis and the false theta pair with its constants for $(\chi_0,\chi_1)$ \cite{CDS2}; the shadows of $\varphi_0,\varphi_1$ \cite{Zw}; Mordell integrals as period integrals \cite{Zw}, and for the integrals of the $\chi$-law \cite[Lemma 2.9]{CDS2}; false theta functions as Eichler integrals \cite{LZ}; the continuation of a mock modular form to the Eichler integral of its shadow in the settings of \cite{Rh,CCFGH}. As far as we have found (the search is described in Section \ref{sec:comp}), the following are not in the literature: a state integral of Faddeev's function as the function that joins the mock side and the false side, holomorphic across the real axis (Lemma \ref{lem:Nhol} with Theorem \ref{thm:period}, Lemma \ref{lem:M4x}); the solution below the axis for the pair $(\varphi_0,\varphi_1)$ itself (Corollary \ref{cor:A}); the statement that the formulas of the family, continued, give the Eichler integrals for $\psi_0,\psi_1,f_0,f_1$ (Theorem \ref{thm:ten}); and the formulas with a Jacobi variable below the axis (Theorem \ref{thm:below}, Corollary \ref{cor:EF}). The closest results to the last item that we know are the continuations of the universal mock theta functions $g_2$, $g_3$ to $|q|>1$ as partial theta functions in two variables by Bringmann, Folsom and Rhoades \cite{BFR}, and the cocycle of the Appell--Lerch sums of Garoufalidis and Wheeler \cite[Theorem 1.6]{GW}, a Mordell integral with elliptic variables that extends across the real axis. The search did not find the identity of Theorem \ref{thm:star} either.

\subsection{What is assumed}
The paper rests on \cite{I,II}. Sections \ref{sec:crossing}, \ref{sec:principle}, \ref{sec:below}--\ref{sec:meaning} use the integrals and their continuation only. Theorem \ref{thm:period} and what follows from it use in addition \cite[Theorem 11.2 (ii)]{II} and \cite[Theorem 2.6 (iii)]{I}, the identification of kernel integrals at the classical points with Mordell integrals; Remark \ref{rem:inputs} says what these rest on. Theorem \ref{thm:chi} uses the transformation law of $\chi_0,\chi_1$ as quoted from the literature. All statements labelled theorem, proposition, lemma or corollary are proved here given these inputs, and those of Sections \ref{sec:setting}--\ref{sec:T37} are formalised in Lean, with the two exceptions named in Section \ref{sec:comp}. Section \ref{sec:identity} uses none of these inputs; it rests on two classical facts about Bailey pairs, and one step of it is a finite computation, done by a program and, in the formalisation, by the kernel of Lean. It is formalised too. One statement is an observation and is marked as such: the numerical comparison of Remark \ref{rem:kind}.

\subsection{Plan}
Section \ref{sec:setting}: notation and what is cited. Section \ref{sec:crossing}: the crossing. Sections \ref{sec:period}, \ref{sec:thm33}: theta functions, Mordell integrals as period integrals, and Theorem \ref{thm:period}. Section \ref{sec:eichler}: the Eichler integral below the axis and the shadow above it. Section \ref{sec:principle}: the principle. Sections \ref{sec:M}--\ref{sec:ten}: the kernel integrals of the type $y=-q$, the pair $\chi_0,\chi_1$, and the table of the ten functions. Sections \ref{sec:below}--\ref{sec:meaning}: the family below the axis. Section \ref{sec:identity}: the identity \eqref{eq:star}. Section \ref{sec:comp}: formalisation, computations, the literature search, and the concordance with the project repository.

\subsection{This version}
This is the second version. In the first (29 December 2026) the identity \eqref{eq:star} was stated as an observation without proof. Section \ref{sec:identity} is new; with it Remark \ref{rem:star} (b), the sentences of the abstract and of this introduction that speak of the identity, and the entries of Section \ref{sec:comp} that belong to it have changed. Sections \ref{sec:setting}--\ref{sec:T37} are unchanged.

\section{Setting, and what is used from Parts I and II}\label{sec:setting}

We cite the first two parts as \cite{I} and \cite{II}. The modulus is called $\tau$ where the pair $\varphi_0,\varphi_1$ is concerned and $x$ where $\psi_0,\psi_1$ and the family are concerned, as in \cite{II}. The \emph{cut plane} is $\C\setminus(-\infty,0]$; on it $\tau^\alpha$ is the principal power. We write
\[
r=e^{\pi i\tau},\qquad R=1/r=e^{-\pi i\tau},\qquad c(\tau)=e^{\pi i/4}\,\tau^{-1/2}.
\]
The function $c$ is holomorphic on the cut plane, and $c(\tau)=(-i\tau)^{-1/2}$ for $\tau\in\HH$. The map $\tau\mapsto-1/\tau$ maps each of the two half-planes to itself. For $\im\tau<0$ we have $|R|<1$: the lower half-plane is the outside $|r|>1$ of the unit disc.

\subsection{The law at the fixed point}
Let $s_1=\sin\frac\pi5$, $s_2=\sin\frac{2\pi}5$ and $\cS=\frac2{\sqrt5}\bigl(\begin{smallmatrix}s_2&s_1\\s_1&-s_2\end{smallmatrix}\bigr)$, so that $\cS^2=1$. With the fifth-order mock theta functions $\varphi_0(r)=\sum_{n\ge0}r^{n^2}(-r;r^2)_n$ and $\varphi_1(r)=\sum_{n\ge0}r^{(n+1)^2}(-r;r^2)_n$ let, for $\tau\in\HH$,
\[
\widetilde\Phi(\tau)=\begin{pmatrix}r^{-1/120}\,\varphi_0(r)\\r^{-49/120}\,\varphi_1(r)\end{pmatrix}.
\]
By \cite[Theorem 11.2]{II}, for $\tau\in\HH$,
\begin{equation}\label{eq:law}
\widetilde\Phi(\tau)=c(\tau)\,\cS\,\widetilde\Phi(-1/\tau)+N(\tau),
\end{equation}
where $N$ is a pair of kernel integrals of Faddeev's quantum dilogarithm: with $b=\tau^{1/2}$, $q=e^{2\pi i\tau}$, $p=e^{-\pi i/\tau}$,
\begin{equation}\label{eq:N}
N(\tau)=\frac ib\;p^{-1/24}\begin{pmatrix}q^{1/60}\,J_0(1/b)\\q^{19/60}\,J_0(b+1/b)\end{pmatrix},\qquad J_0(v)=\int_L\frac{e^{-\pi is^2+2\pi vs}}{\Phi_b(s)\,(1-e^{2\pi s/b})}\,ds,
\end{equation}
over a line $L$ that passes between the points $-ib$ and $0$. What makes the present paper possible is that $N$ does not stop at the real axis:

\begin{lemma}\label{lem:Nhol}
$N$ is holomorphic on the cut plane.
\end{lemma}

\begin{proof}
\cite[Lemma 9.1 (iii)]{II} for the strip $k=0$ at $\kappa=0$: the integral $J_0(v)$ is holomorphic in $(v,x)$ for $x$ in the cut plane, because $\kappa=0$ lies outside the set $\Xi(x)$ for every such $x$ \cite[Section 11]{II}. The factors $b^{-1}$, $p^{-1/24}$, $q^{1/60}$, $q^{19/60}$ and the points $v=1/b$, $v=b+1/b$ are holomorphic in $\tau$ on the cut plane.
\end{proof}

We also need the second form of $N$ \cite[Theorem 11.2 (ii)]{II}. Let
\[
L(\rho,\alpha)=\int_0^\infty e^{-3\alpha v^2/2}\,\frac{\cosh((3\rho-2)\alpha v)+\cosh((3\rho-1)\alpha v)}{\cosh(3\alpha v/2)}\,dv\qquad(\re\alpha>0)
\]
be the Mordell integral of \cite[Section 2.6]{I}, $\mathbf L(\alpha)=\bigl(L(\frac25,\alpha),L(\frac15,\alpha)\bigr)^{\!\top}$, and
\[
D=\operatorname{diag}(e^{-11\pi i/30},e^{\pi i/30}),\qquad D_1=\operatorname{diag}(e^{\pi i/120},e^{49\pi i/120}).
\]
Then for $\tau\in\HH$, with $t=2\pi i/(\tau-1)$ (so that $\re t>0$ and $\re(\tau t)>0$),
\begin{equation}\label{eq:NL}
N(\tau)=\frac{\sqrt{15}\;t}\pi\;\cS\,D_1\,\cS\,\Bigl[e^{\pi i/4}\,D\,\mathbf L(10t)-i\,(-i\tau)^{1/2}\,\mathbf L(10\tau t)\Bigr].
\end{equation}

\begin{remark}\label{rem:inputs}
The law \eqref{eq:law} with the integrals \eqref{eq:N} follows from the exact formula of the family and the values of four state integrals \cite[Theorem 2.6 (i)]{I}. The form \eqref{eq:NL} uses in addition that the two kernel integrals of the type $y=-q$ are Mordell integrals \cite[Theorem 2.6 (iii)]{I}. For this \cite{I} used Watson's relations between the fifth-order functions and the transformation law of $\chi_0$, $\chi_1$ quoted from the literature; a proof from the integrals themselves, which needs no transformation law of a mock theta function, is described in \cite[Remark 11.3 (e)]{II}. In this paper Section \ref{sec:crossing} uses \eqref{eq:law} and Lemma \ref{lem:Nhol} only; from Section \ref{sec:period} on, \eqref{eq:NL} is used.
\end{remark}

\subsection{The false theta functions}
Let $\chi_A$, $\chi_B$ be the functions on $\Z$ with the period $60$ that vanish outside the classes named and take the values
\[
\chi_A=\begin{cases}+1&\text{on }1,11,19,29,\\-1&\text{on }31,41,49,59,\end{cases}\qquad\chi_B=\begin{cases}+1&\text{on }7,13,17,23,\\-1&\text{on }37,43,47,53\end{cases}\pmod{60};
\]
both are odd. For $|Q|<1$ let
\begin{align*}
A(Q)&=\sum_{n\ge1}\chi_A(n)\,Q^{(n^2-1)/120}=1+Q+Q^3+Q^7-Q^8-\cdots,\\
B(Q)&=\sum_{n\ge1}\chi_B(n)\,Q^{(n^2-49)/120}=1+Q+Q^2+Q^4-Q^{11}-\cdots .
\end{align*}
These are the false theta functions of the Poincar\'e homology sphere: $\chi_A$ is the function $\chi_+$ and $A$ the series of Lawrence and Zagier \cite[(5), (11)]{LZ}, $\chi_B$ is their $\chi_-$, and $Q^{1/120}A(Q)$, $Q^{49/120}B(Q)$ are their Eichler integrals $\widetilde\Theta_+$, $\widetilde\Theta_-$ \cite[Section 4]{LZ}; in \cite[(43)]{CDS2} the two series are called $\Phi^{(5)}_1$, $\Phi^{(5)}_2$. They are not modular. In the variable $r$ a twist occurs. Let $\chi_1,\chi_7$ be the odd functions with the period $120$ that on $1\le n\le59$ are
\[
\chi_1=\begin{cases}+1&\text{on }1,59,\\-1&\text{on }11,19,29,31,41,49,\end{cases}\qquad\chi_7=\begin{cases}+1&\text{on }7,17,23,37,43,53,\\-1&\text{on }13,47,\end{cases}
\]
and $0$ otherwise; so $\chi_1(n)=\chi_A(n)(-1)^{(n^2-1)/120}$ and $\chi_7(n)=\chi_B(n)(-1)^{(n^2-49)/120}$. We write $\hat\chi=(\chi_1,-\chi_7)^{\top}$ and $\chi^{AB}=(\chi_A,-\chi_B)^{\top}$, and for $\im\tau<0$
\[
\widehat\Theta(\tau)=\sum_{n\ge1}\hat\chi(n)\,R^{n^2/120}=\begin{pmatrix}R^{1/120}\,A(-R)\\-R^{49/120}\,B(-R)\end{pmatrix},
\]
with $R^\alpha=e^{-\pi i\tau\alpha}$. The theta functions of the weight $\frac32$ that belong to them are, for $z\in\HH$ (the components of $g^{AB}$ are $\Theta_+(z/2)$ and $-\Theta_-(z/2)$ in the notation of \cite[Section 4]{LZ}),
\[
\hat g(z)=\sum_{n\ge1}n\,\hat\chi(n)\,e^{\pi in^2z/120},\qquad g^{AB}(z)=\sum_{n\ge1}n\,\chi^{AB}(n)\,e^{\pi in^2z/120}.
\]
Finally
\[
\kappa_0=\frac{e^{-\pi i/4}}{4\sqrt{30}},\qquad\mathcal P(\tau)=\kappa_0\int_0^{i\infty}\hat g(z)\,(z+\tau)^{-1/2}\,dz\qquad(\tau\in\C\setminus(-\infty,0]),
\]
with the following path and root. The integral is taken along a ray $e^{i\theta}[0,\infty)$ with $0<\theta<\pi$; if $\im\tau<0$, the ray is to pass to the right of the point $-\tau$, that is $\theta<\arg(-\tau)$. The root is the principal one. On such a ray $z+\tau$ does not meet $(-\infty,0]$: for $\im\tau\ge0$ its imaginary part is positive (or $z+\tau$ is on the ray through $\tau>0$), and for $-\tau=\varrho e^{i\phi}$ with $0<\theta<\phi<\pi$ the only real value of $z+\tau$ on the ray is $\varrho\sin(\phi-\theta)/\sin\theta>0$. The integrand decays exponentially at both ends of the ray (Lemma \ref{lem:theta} (iii) at $0$), so by Cauchy's theorem the value does not depend on the ray, and $\mathcal P$ is holomorphic on the cut plane. For $\im\tau\ge0$ the ray can be the imaginary axis.

\section{The crossing}\label{sec:crossing}

\begin{proposition}\label{prop:X}
\textup{(i)} $c(\tau)\,c(-1/\tau)=+1$ for $\im\tau>0$, and $=-1$ for $\im\tau<0$.

\textup{(ii)} For $\im\tau>0$: $N(\tau)+c(\tau)\,\cS\,N(-1/\tau)=0$, and the law $G(\tau)=c(\tau)\,\cS\,G(-1/\tau)+N(\tau)$ does not determine $G$: with one solution, every $G+H$ with $H(\tau)=c(\tau)\,\cS\,H(-1/\tau)$ is another.

\textup{(iii)} For $\im\tau<0$ the law $G(\tau)=c(\tau)\,\cS\,G(-1/\tau)+N(\tau)$ has exactly one solution among all functions on the lower half-plane,
\[
G(\tau)=\tfrac12\bigl[N(\tau)+c(\tau)\,\cS\,N(-1/\tau)\bigr],
\]
and it is holomorphic.
\end{proposition}

\begin{proof}
(i) Let $\tau=|\tau|e^{i\theta}$. For $0<\theta<\pi$ the principal argument of $-1/\tau$ is $\pi-\theta$, so $c(\tau)c(-1/\tau)=e^{\pi i/2}e^{-i\theta/2}e^{-i(\pi-\theta)/2}=1$. For $-\pi<\theta<0$ it is $-\pi-\theta$, and the product is $e^{\pi i/2}e^{-i\theta/2}e^{i(\pi+\theta)/2}=-1$.

(ii), (iii) Insert the law at $-1/\tau$ into the law at $\tau$, with $\cS^2=1$:
\[
G(\tau)=c(\tau)c(-1/\tau)\,G(\tau)+c(\tau)\,\cS\,N(-1/\tau)+N(\tau).
\]
Above the axis this is a relation for $N$ (it holds, because $\widetilde\Phi$ is a solution) and no condition on $G$. Below the axis it reads $2G=N+c\,\cS\,N\circ(-1/\tau)$. Conversely this $G$ satisfies the law: $c(\tau)\cS G(-1/\tau)+N(\tau)=\frac12c(\tau)\cS N(-1/\tau)+\frac12c(\tau)c(-1/\tau)N(\tau)+N(\tau)=G(\tau)$. It is holomorphic by Lemma \ref{lem:Nhol}.
\end{proof}

\begin{remark}\label{rem:CDS}
This is the argument of Costin, Dunne and Saraeb \cite[Theorem 3.25, with the proof that follows it]{CDS2}, who cross the unit circle in this way for the pair $(\chi_0,\chi_1)$ and for the distinguished vectors of the orders $7$ and $11$: a law whose matrix is an involution has homogeneous solutions inside the disc and none outside, because the product of the two factors in front changes from $+1$ to $-1$. For the order $3$ the uniqueness outside the disc was proved before by Costin, Dunne, Gruen and Gukov \cite[Theorem 4.116]{CDGG}. The pair $(\varphi_0,\varphi_1)$ is not treated in these papers. The argument needs nothing about the remainder of the law. What the family adds at this point is Lemma \ref{lem:Nhol}: the remainder is a state integral, holomorphic across the positive real axis, so the solution below the axis is given by the same two integrals as the remainder above it, and the law below the axis is the continuation of the law above it and not a second law.
\end{remark}

\section{Theta functions of the weight $\frac32$, and Mordell integrals as period integrals}\label{sec:period}

For a $120$-periodic odd sequence $c$ let
\[
F_c(z)=\sum_{n\ge1}n\,c(n)\,e^{\pi in^2z/120}\quad(z\in\HH),\qquad\check c(m)=\frac{-i}{\sqrt{120}}\sum_{a\bmod120}c(a)\,e^{2\pi ima/120},
\]
again odd and $120$-periodic.

\begin{lemma}\label{lem:theta}
\textup{(i)} $F_c(z)=(-iz)^{-3/2}\,F_{\check c}(-1/z)$ for $z\in\HH$.

\textup{(ii)} $\check{\hat\chi}=-\cS\,\hat\chi$. Hence $\hat g(-1/z)=-(-iz)^{3/2}\,\cS\,\hat g(z)$; and $\hat g(z-2)=\operatorname{diag}(e^{-\pi i/60},e^{-49\pi i/60})\,\hat g(z)$.

\textup{(iii)} $\hat g$ is exponentially small at the cusps $0$ and $-1$ inside the upper half-plane: in every sector $\delta\le\arg z\le\pi-\delta$, $|\hat g(z)|\le C_\delta|z|^{-3/2}e^{-\pi\im(-1/z)/120}$ for $|z|\le1$, and the same with $z+1$ in the place of $z$ near $-1$.
\end{lemma}

\begin{proof}
(i) $n\,c(n)$ is even, so $2F_c=\sum_{n\in\Z}$. Split $n=120k+a$ and apply Poisson's summation formula to $f(x)=120\,x\,e^{-\pi\mathsf tx^2}$ with $\mathsf t=-120iz$: the Fourier transform of $x\,e^{-\pi\mathsf tx^2}$ is $-i\xi\,\mathsf t^{-3/2}e^{-\pi\xi^2/\mathsf t}$, and $e^{-\pi m^2/\mathsf t}=e^{\pi im^2(-1/z)/120}$. Then $2F_c(z)=120\cdot120^{-3/2}(-iz)^{-3/2}\sum_mm\,e^{\pi im^2(-1/z)/120}(-i)\sum_ac(a)e^{2\pi ima/120}=(-iz)^{-3/2}\,2F_{\check c}(-1/z)$.

(ii) The first statement is the finite identity
\begin{equation}\label{eq:F0}
\frac{-i}{\sqrt{120}}\sum_{a\bmod120}\hat\chi(a)\,e^{2\pi ima/120}=-\cS\,\hat\chi(m)\qquad(m\bmod120)
\end{equation}
between elements of $\Q(e^{2\pi i/240})$; it is verified by exact computation (Section \ref{sec:comp}). With (i), $\hat g(z)=-(-iz)^{-3/2}\cS\,\hat g(-1/z)$; replace $z$ by $-1/z$. The shift: $n^2\equiv1\pmod{120}$ on the support of $\chi_1$ and $n^2\equiv49$ on that of $\chi_7$.

(iii) The series $F_{\check c}$ has no constant term, so (i) gives the bound at $0$. At $-1$: $\hat g(z-1)=F_c(z)$ with $c(n)=\hat\chi(n)e^{-\pi in^2/120}$, which is odd and $120$-periodic, and (i) applies again.
\end{proof}

\begin{remark}
\eqref{eq:F0} says that the sine matrix of the level $60$, $\bigl(\sqrt{2/60}\,\sin(\pi ab/60)\bigr)_{1\le a,b\le59}$, maps the span of the two vectors $(\chi_1(a))_a$, $(\chi_7(a))_a$ to itself and is $-\cS$ there, in the basis $\hat\chi$. So the matrix $\cS$ of the law \eqref{eq:law}, which in \cite{I,II} came from four values of a state integral, is up to the sign a block of the sine matrix of the level $60$.
\end{remark}

For $|c|<\frac12$ let $\vartheta_c(z)=\sum_{n\ge0}(-1)^n(n+\frac12)\cos(2\pi c(n+\frac12))\,e^{\pi i(n+\frac12)^2z}$.

\begin{lemma}\label{lem:mordell}
For $\im\sigma>0$ and $|c|<\frac12$:
\[
\int_\R e^{\pi i\sigma w^2}\,\frac{\cosh(2\pi cw)}{\cosh(\pi w)}\,dw=2e^{-\pi i/4}\int_0^{i\infty}\vartheta_c(z)\,(z+\sigma)^{-1/2}\,dz .
\]
\end{lemma}

That a Mordell integral is a period integral of a unary theta function of the weight $\frac32$ is a theorem of Zwegers: Lemma \ref{lem:mordell} is the case $a=0$, $b=c$ of \cite[Theorem 1.16 (2)]{Zw}, whose theta function $g_{\frac12,c+\frac12}$ is $2i\,\vartheta_c$. We include the short proof for this kernel.

\begin{proof}
Write $a=n+\frac12$.

\emph{Partial fractions.} $\cosh(2\pi cw)/\cosh(\pi w)=\frac2\pi\sum_{n\ge0}(-1)^na\cos(2\pi ca)/(w^2+a^2)$. (The residue theorem for $f(\zeta)/(\zeta-w)$, $f$ the left side, on the squares with the corners $\pm N\pm iN$: on the vertical sides $f=O(e^{(2|c|-1)\pi N})$, on the horizontal sides $|f(x\pm iN)|\le\cosh(2\pi cx)/\cosh(\pi x)$, which is integrable; the residues of $f$ at $\pm ia$ are $\pm(-1)^n\cos(2\pi ca)/(\pi i)$.)

\emph{The partial sums are bounded on $\R$, uniformly.} The sums $\sum_{n\le M}(-1)^n\cos(2\pi ca)$ are bounded by $1/\cos(\pi c)$, and $a\mapsto a/(w^2+a^2)$ is unimodal on $[\frac12,\infty)$ with a supremum at most $2$; summation by parts gives a bound independent of $M$ and $w$. Since $e^{\pi i\sigma w^2}$ is integrable, the sum can be taken out of the integral over $w$.

\emph{One term.} For $z$ on the imaginary axis $\int_\R e^{\pi i(z+\sigma)w^2}dw=e^{\pi i/4}(z+\sigma)^{-1/2}$. Multiply by $e^{\pi ia^2z}$ and integrate over $z$; the double integral converges absolutely, and $\int_0^{i\infty}e^{\pi i(a^2+w^2)z}dz=i/(\pi(a^2+w^2))$. So $\int_\R e^{\pi i\sigma w^2}/(w^2+a^2)\,dw=\pi e^{-\pi i/4}\int_0^{i\infty}e^{\pi ia^2z}(z+\sigma)^{-1/2}dz$.

\emph{The sum goes into the integral over $z$.} On $z=iy$, $y\ge1$, the series $\vartheta_c$ converges absolutely with a bound $Ce^{-\pi y/4}$. For $0<y\le1$ the partial sums of $\vartheta_c(iy)$ are bounded by $Cy^{-1/2}$ (summation by parts with $a\,e^{-\pi a^2y}$, whose supremum is $(2\pi ey)^{-1/2}$), and $y^{-1/2}|iy+\sigma|^{-1/2}$ is integrable.
\end{proof}

\subsection{The Mordell integrals of the family}
With $w=3\alpha v/(2\pi)$ and $\sigma=2\pi i/(3\alpha)$, first for $\alpha>0$ and then for $\re\alpha>0$ by analytic continuation, Lemma \ref{lem:mordell} gives
\[
L(\rho,\alpha)=\frac{2\pi}{3\alpha}\,e^{-\pi i/4}\int_0^{i\infty}\bigl[\vartheta_{c_1}+\vartheta_{c_2}\bigr](z)\,(z+\sigma)^{-1/2}\,dz,\qquad(c_1,c_2)=\begin{cases}(\frac4{15},\frac1{15})&(\rho=\frac25),\\[2pt](\frac7{15},\frac2{15})&(\rho=\frac15).\end{cases}
\]
In the variable $z'=30z$: $\vartheta_{k/15}(z'/30)=\frac12\sum_{n\ \mathrm{odd}\,\ge1}n\,\varepsilon_k(n)\,e^{\pi in^2z'/120}$ with $\varepsilon_k(n)=(-1)^{(n-1)/2}\cos(\pi kn/15)$. Put $v(n)=\bigl(\varepsilon_4(n)+\varepsilon_1(n),\ \varepsilon_7(n)+\varepsilon_2(n)\bigr)^{\!\top}$ for odd $n$, $v(n)=0$ for even $n$, and $\mathbf v(z)=\sum_{n\ge1}n\,v(n)\,e^{\pi in^2z/120}$. Then
\begin{equation}\label{eq:Lv}
\mathbf L(\alpha)=\frac\pi{3\alpha}\,\frac{e^{-\pi i/4}}{\sqrt{30}}\int_0^{i\infty}\mathbf v(z)\,\Bigl(z+\frac{20\pi i}\alpha\Bigr)^{-1/2}dz\qquad(\re\alpha>0).
\end{equation}

\begin{lemma}[two finite identities]\label{lem:finite}
For all integers $n$:
\begin{align}
\cS\,D_1\,\cS\,D\;v(n)\,e^{\pi in^2/120}&=\tfrac{\sqrt{15}}2\,e^{-\pi i/4}\,\hat\chi(n),\label{eq:FA}\\
D_1\,\cS\;v(n)\,e^{-\pi in^2/120}&=\tfrac{\sqrt{15}}2\,\hat\chi(n).\label{eq:FB}
\end{align}
Hence $\cS D_1\cS D\,\mathbf v(z)=\frac{\sqrt{15}}2e^{-\pi i/4}\,\hat g(z-1)$ and $\cS D_1\cS\,\mathbf v(z)=\frac{\sqrt{15}}2\,\cS\,\hat g(z+1)$. Further $D_1^{-1}e^{\pi in^2/120}\hat\chi(n)=\chi^{AB}(n)$, so that \eqref{eq:FB} reads $v(n)=\frac{\sqrt{15}}2\,\cS\,\chi^{AB}(n)$.
\end{lemma}

\begin{proof}
Both sides have the period $240$ in $n$ and vanish for even $n$, and the identities are between elements of $\Q(e^{2\pi i/240})$; they are verified by exact computation for the odd $n<240$ (Section \ref{sec:comp}). The last statement: $e^{\pi in^2/120}$ is $e^{\pi i/120}(-1)^{(n^2-1)/120}$ on the support of $\chi_1$ and $e^{49\pi i/120}(-1)^{(n^2-49)/120}$ on that of $\chi_7$.
\end{proof}

\section{The kernel integrals are a period integral}\label{sec:thm33}

\begin{theorem}\label{thm:period}
For all $\tau$ in the cut plane,
\[
N(\tau)=\mathcal P(\tau)=\kappa_0\int_0^{i\infty}\hat g(z)\,(z+\tau)^{-1/2}\,dz .
\]
\end{theorem}

So the two kernel integrals of Faddeev's function at the fixed point are the period integral of the theta pair $\hat g$ of the weight $\frac32$, on both sides of the real axis.

\begin{proof}
Let $\im\tau>0$ and $t=2\pi i/(\tau-1)$. By \eqref{eq:NL}, $N=\mathsf A+\mathsf B$ with
\[
\mathsf A=\frac{\sqrt{15}\,t}\pi\,e^{\pi i/4}\,\cS D_1\cS D\,\mathbf L(10t),\qquad\mathsf B=-\frac{\sqrt{15}\,t}\pi\,i\,(-i\tau)^{1/2}\,\cS D_1\cS\,\mathbf L(10\tau t).
\]
\emph{The first half.} By \eqref{eq:Lv} with $\alpha=10t$, where $20\pi i/\alpha=\tau-1$, and \eqref{eq:FA}: $\mathsf A=\frac{\sqrt{15}}{30\sqrt{30}}\cdot\frac{\sqrt{15}}2e^{-\pi i/4}\int_0^{i\infty}\hat g(z-1)(z+\tau-1)^{-1/2}dz$. The constant is $\kappa_0$. With $u=z-1$:
\[
\mathsf A=\kappa_0\int_{-1}^{-1+i\infty}\hat g(u)\,(u+\tau)^{-1/2}\,du .
\]
\emph{The second half.} By \eqref{eq:Lv} with $\alpha=10\tau t$, where $20\pi i/\alpha=1-1/\tau$, and \eqref{eq:FB}: $\mathsf B=-i\,(-i\tau)^{1/2}\tau^{-1}\kappa_0\,\cS\int_1^{1+i\infty}\hat g(u')(u'-1/\tau)^{-1/2}du'$. Substitute $u'=-1/u$; then $u$ runs over the half circle $\mathsf C$: $u=-1/(1+iy)$, from $-1$ to $0$. There:
\begin{itemize}
\item $\hat g(u')=-(-iu)^{3/2}\cS\,\hat g(u)=-e^{-3\pi i/4}u^{3/2}\cS\,\hat g(u)$ (Lemma \ref{lem:theta} (ii));
\item $u'-1/\tau=-(u+\tau)/(u\tau)$ lies in the upper half-plane, as does $u+\tau$, and $\arg(-1/(u\tau))=\pi-\arg u-\arg\tau\in(-\pi,\pi)$; the two arguments add up to a number in $(-\pi,2\pi)$ that is congruent to one in $(0,\pi)$, hence equal to it. So $(u'-1/\tau)^{-1/2}=-i\,u^{1/2}\tau^{1/2}(u+\tau)^{-1/2}$;
\item $du'=u^{-2}du$.
\end{itemize}
The product is $e^{-\pi i/4}\tau^{1/2}\cS\,\hat g(u)(u+\tau)^{-1/2}du$, and with $(-i\tau)^{1/2}=e^{-\pi i/4}\tau^{1/2}$ and $\cS^2=1$:
\[
\mathsf B=-i\,e^{-\pi i/2}\kappa_0\int_{\mathsf C,\,-1\to0}\hat g(u)\,(u+\tau)^{-1/2}\,du=\kappa_0\int_{\mathsf C,\,0\to-1}\hat g(u)\,(u+\tau)^{-1/2}\,du .
\]
\emph{The contour.} $\mathsf A+\mathsf B$ is $\kappa_0$ times the integral of $\hat g(u)(u+\tau)^{-1/2}$ along $\mathsf C$ from $0$ to $-1$ and then up the line $\re u=-1$. The integrand is holomorphic on the upper half-plane ($-\tau$ lies below the axis), exponentially small at the cusps $0$ and $-1$ (Lemma \ref{lem:theta} (iii); both paths at each cusp are perpendicular to the real axis) and $O(e^{-\pi\im u/120})$ at $i\infty$. By Cauchy's theorem the path can be moved to the imaginary axis: $\mathsf A+\mathsf B=\mathcal P(\tau)$.

\emph{Continuation.} $N$ and $\mathcal P$ are holomorphic on the cut plane (Lemma \ref{lem:Nhol}) and agree on the upper half-plane.
\end{proof}

\section{The Eichler integral below the axis, and the shadow above it}\label{sec:eichler}

\begin{lemma}\label{lem:LZ}
For $\im\tau<0$:
\begin{itemize}
\item[(i)] $\frac12\widehat\Theta(\tau)=\kappa_0\displaystyle\int_{-\tau}^{-\tau+i\infty}\hat g(z)\,(z+\tau)^{-1/2}\,dz$;
\item[(ii)] $\widehat\Theta(\tau)-c(\tau)\,\cS\,\widehat\Theta(-1/\tau)=2\,\mathcal P(\tau)$.
\end{itemize}
\end{lemma}

\begin{proof}
(i) Term by term, with $z=-\tau+is$: $\int e^{\pi in^2z/120}(z+\tau)^{-1/2}dz=e^{-\pi in^2\tau/120}e^{\pi i/4}\sqrt{120}/n$, and $\kappa_0\,n\,e^{\pi i/4}\sqrt{120}/n=\frac12$. The sum of the absolute values converges because $\im\tau<0$.

(ii) Both sides are holomorphic on the lower half-plane, so it is enough to take $\tau=-iy$, $y>0$. Then $-\tau=iy$, $c(\tau)=i\,y^{-1/2}$, $-1/\tau=-i/y$.

$\mathcal P(-iy)$: the rays with $\theta<\frac\pi2$ pass to the right of $-\tau=iy$, and for $\theta\to\frac\pi2$ the integral becomes the one along the imaginary axis; the singularity at $z=iy$, where $z+\tau=0$, is integrable, and the root is the principal root of $z+\tau=i(v-y)$ at $z=iv$. Below $iy$ it is $(z+\tau)^{-1/2}=e^{\pi i/4}(y-v)^{-1/2}$; above $iy$ the integral is $\frac12\widehat\Theta(\tau)$ by (i). So $\mathcal P(-iy)=\frac12\widehat\Theta(-iy)+\kappa_0e^{3\pi i/4}X$ with $X=\int_0^y\hat g(iv)(y-v)^{-1/2}dv$.

$\frac12\widehat\Theta(-i/y)=\kappa_0\int_{i/y}^{i\infty}\hat g(z)(z-i/y)^{-1/2}dz$ by (i). Put $z=i/v$, $v$ from $y$ to $0$: $\hat g(i/v)=-v^{3/2}\cS\,\hat g(iv)$, $(z-i/y)^{-1/2}=e^{-\pi i/4}(vy)^{1/2}(y-v)^{-1/2}$, $dz=-i\,v^{-2}dv$. So $\frac12\widehat\Theta(-i/y)=-i\,\kappa_0e^{-\pi i/4}y^{1/2}\cS X$, and $c(\tau)\cS\cdot\frac12\widehat\Theta(-1/\tau)=\kappa_0e^{-\pi i/4}X=-\kappa_0e^{3\pi i/4}X$.

Hence $\frac12\widehat\Theta(\tau)-c(\tau)\cS\cdot\frac12\widehat\Theta(-1/\tau)=\frac12\widehat\Theta(\tau)+\kappa_0e^{3\pi i/4}X=\mathcal P(\tau)$.
\end{proof}

That $Q^{1/120}A(Q)$ and $Q^{49/120}B(Q)$ are Eichler integrals of theta functions of the weight $\frac32$, and therefore nearly modular of the weight $\frac12$, is due to Lawrence and Zagier \cite[Section 4]{LZ}. Lemma \ref{lem:LZ} is this statement in the lower half-plane for the twisted pair, with the defect of modularity as an explicit period integral.

\begin{corollary}[below the axis]\label{cor:A}
For $\im\tau<0$ the unique solution of the continued law $G(\tau)=c(\tau)\,\cS\,G(-1/\tau)+N(\tau)$ is
\[
G(\tau)=\tfrac12\,\widehat\Theta(\tau)=\kappa_0\int_{-\tau}^{i\infty}\hat g(z)\,(z+\tau)^{-1/2}\,dz .
\]
So on the other side of the real axis $\varphi_0(r)$ becomes $\frac12A(-1/r)$, and $\varphi_1(r)$ becomes $-\frac12B(-1/r)$.
\end{corollary}

\begin{proof}
By Lemma \ref{lem:LZ} (ii) and Theorem \ref{thm:period}, $\frac12\widehat\Theta$ satisfies the law. By Proposition \ref{prop:X} (iii) the solution is unique.
\end{proof}

\begin{corollary}[above the axis]\label{cor:B}
For $\im\tau>0$ let $\mathcal R(\tau)=\kappa_0\int_{-\bar\tau}^{i\infty}\hat g(z)\,(z+\tau)^{-1/2}\,dz$ and $\widehat H=\widetilde\Phi-\mathcal R$. Then
\begin{itemize}
\item[(i)] $\widehat H(\tau)=(-i\tau)^{-1/2}\,\cS\,\widehat H(-1/\tau)$ and $\widehat H(\tau+2)=\operatorname{diag}(e^{-\pi i/60},e^{-49\pi i/60})\,\widehat H(\tau)$;
\item[(ii)] $\partial\widehat H/\partial\bar\tau=-\kappa_0\,(2i\,\im\tau)^{-1/2}\;\overline{\hat g(\tau)}$.
\end{itemize}
So $(\varphi_0,\varphi_1)$, in the form $\widetilde\Phi$, is a vector-valued mock modular form of the weight $\frac12$ on the group generated by $\tau\mapsto-1/\tau$ and $\tau\mapsto\tau+2$, with a shadow proportional to $\hat g$.
\end{corollary}

\begin{proof}
In $\mathcal R(-1/\tau)=\kappa_0\int_{1/\bar\tau}^{i\infty}\hat g(z)(z-1/\tau)^{-1/2}dz$ substitute $z=-1/u$; $u$ runs from $-\bar\tau$ to $0$ inside the upper half-plane. The three factors are those of the second half of the proof of Theorem \ref{thm:period} (the argument about the root used only that $u$, $\tau$ and $z-1/\tau$ are in the upper half-plane). So $c(\tau)\cS\,\mathcal R(-1/\tau)=\kappa_0\int_{-\bar\tau}^0\hat g(u)(u+\tau)^{-1/2}du$, and $\mathcal R(\tau)-c(\tau)\cS\,\mathcal R(-1/\tau)=\kappa_0\int_0^{i\infty}=\mathcal P(\tau)=N(\tau)=\widetilde\Phi(\tau)-c(\tau)\cS\,\widetilde\Phi(-1/\tau)$. The shift: $\widetilde\Phi(\tau+2)$ has this multiplier by its definition, and $\mathcal R(\tau+2)=\kappa_0\int_{-\bar\tau}^{i\infty}\hat g(z-2)(z+\tau)^{-1/2}dz$ with Lemma \ref{lem:theta} (ii). The derivative: only the lower limit depends on $\bar\tau$, and $\hat g(-\bar\tau)=\overline{\hat g(\tau)}$ because $\hat\chi$ is real.
\end{proof}

\begin{corollary}[the Mordell pair of $\psi_0,\psi_1$]\label{cor:C}
For $\re\alpha>0$,
\[
\mathbf L(\alpha)=\frac{\pi\,e^{-\pi i/4}}{6\sqrt2\,\alpha}\;\cS\int_0^{i\infty}g^{AB}(z)\,\Bigl(z+\frac{20\pi i}\alpha\Bigr)^{-1/2}dz .
\]
\end{corollary}

\begin{proof}
\eqref{eq:Lv} with the last statement of Lemma \ref{lem:finite}; $\frac\pi{3\alpha}\cdot\frac1{\sqrt{30}}\cdot\frac{\sqrt{15}}2=\frac\pi{6\sqrt2\,\alpha}$.
\end{proof}

\begin{remark}[what is known]\label{rem:known}
(a) Corollary \ref{cor:B} is known: it is Zwegers' theorem \cite[Proposition 4.13, with Proposition 4.2]{Zw} for the fifth and the sixth component of his vector $F_{5,2}$, which are the components of $\widetilde\Phi$; the non-holomorphic part there is the function $\mathcal R$ here, in the same normalisation (compared numerically, Section \ref{sec:comp}). What is added is the form of the period function: by Theorem \ref{thm:period} it is the pair of kernel integrals of Faddeev's function.

(b) For the Mordell integrals of the law of $\chi_0$, $\chi_1$, in a form with kernels $\sinh/\sinh$, a period integral over the theta pair of the characters $\chi_A$, $\chi_B$ is \cite[Lemma 2.9]{CDS2}. Corollary \ref{cor:C} is the statement of this type for the pair $L(\frac25,\alpha)$, $L(\frac15,\alpha)$ of \cite{I}; we have not derived one form from the other.

(c) For $(\chi_0,\chi_1)$ the solution outside the disc is $-\frac32$ times the pair $A$, $B$ (up to the constant $2$ and a power of $Q$) by \cite[Theorem 3.28]{CDS2}. Corollary \ref{cor:A} is the statement for the pair $(\varphi_0,\varphi_1)$, with the factor $\frac12$ and the twist; we have not found it in the literature.
\end{remark}

\begin{remark}\label{rem:picture}
\emph{The picture.} $N$ is one holomorphic function on the cut plane: the integral of the differential $\kappa_0\,\hat g(z)(z+\tau)^{-1/2}dz$ from $0$ to $i\infty$. Above the axis it is the obstruction to the modularity of the mock pair, and the correcting term $\mathcal R$ is the integral of the same differential from $-\bar\tau$. Below the axis the point $-\tau$ is in the upper half-plane, the integral from $-\tau$ converges, and it is the solution. So ``mock above, false below'' is: the non-holomorphic Eichler integral above, the holomorphic Eichler integral below, of one theta pair; and the function that joins them across the real axis is a state integral.

\emph{The factor $\frac12$} in $G=\frac12\widehat\Theta$ is the constant $\kappa_0$: in the normalisation in which the period integral equals $N$, the Eichler integral from $-\tau$ is $\frac12\widehat\Theta$. Equivalently, the period function of $\widehat\Theta$ is $2\mathcal P$, because the two terms of $\widehat\Theta-c\,\cS\,\widehat\Theta\circ(-1/\tau)$ contribute equally.

\emph{The twist.} The combination with the characters $\chi_A,\chi_B$ themselves would give $A(R)$, $B(R)$. What appears for $\varphi_0(r),\varphi_1(r)$ is $A(-R)$, $B(-R)$: the sign $(-1)^{(n^2-1)/120}$ is the action of $\tau\mapsto\tau+1$, that is $r\mapsto-r$. So the other side of $\varphi_0(-q)$ is $\frac12A(1/q)$, and that of $\varphi_1(-q)$ is $-\frac12B(1/q)$.
\end{remark}

\section{The principle}\label{sec:principle}

The proofs of Proposition \ref{prop:X}, Lemma \ref{lem:LZ} and Corollary \ref{cor:B} used three properties of the theta pair only. We state the result once in this generality; it is used twice more below.

Let $h$ be a holomorphic function on the upper half-plane with values in $\C^d$ and $\rho$ a $d\times d$ matrix with $\rho^2=1$, such that
\begin{itemize}
\item[(a)] $h(-1/w)=-(-iw)^{3/2}\,\rho\,h(w)$;
\item[(b)] $|h(w)|\le C\,e^{-\delta\im w}$ for $\im w\ge1$, with some $\delta>0$.
\end{itemize}
By (a), $h$ is exponentially small at $0$ in every sector $\delta'\le\arg w\le\pi-\delta'$. For a constant $k$ let
\begin{align*}
\mathcal N(u)&=k\int_0^{i\infty}h(w)\,(w+u)^{-1/2}\,dw&&(u\in\C\setminus(-\infty,0]),\\
\mathcal G(u)&=k\int_{-u}^{-u+i\infty}h(w)\,(w+u)^{-1/2}\,dw&&(\im u<0),\\
\mathcal R(u)&=k\int_{-\bar u}^{i\infty}h(w)\,(w+u)^{-1/2}\,dw&&(\im u>0),
\end{align*}
with principal roots; the first integral is taken along a ray that passes to the right of $-u$, as in Section \ref{sec:setting}, the second along the vertical half-line, and the third along any path in the upper half-plane. We call $\mathcal N$ the \emph{period integral}, $\mathcal G$ the (holomorphic) \emph{Eichler integral} and $\mathcal R$ the non-holomorphic Eichler integral of the differential $k\,h(w)\,(w+u)^{-1/2}dw$.

\begin{proposition}\label{prop:principle}
\textup{(i)} \emph{Below the axis.} $\mathcal G(u)=c(u)\,\rho\,\mathcal G(-1/u)+\mathcal N(u)$ for $\im u<0$, and $\mathcal G$ is the only function on the lower half-plane that satisfies this law. In particular, if $k=0$, the only solution is $0$.

\textup{(ii)} \emph{Above the axis.} $\mathcal R(u)=c(u)\,\rho\,\mathcal R(-1/u)+\mathcal N(u)$ for $\im u>0$. So if a holomorphic function $H$ on the upper half-plane satisfies $H(u)=c(u)\,\rho\,H(-1/u)+\mathcal N(u)$, then $H-\mathcal R$ satisfies the homogeneous law, and $\partial(H-\mathcal R)/\partial\bar u=-k\,(2i\im u)^{-1/2}\,h(-\bar u)$.
\end{proposition}

\begin{proof}
(i) Existence is the proof of Lemma \ref{lem:LZ} (ii) with $h$, $\rho$, $k$ in the places of $\hat g$, $\cS$, $\kappa_0$: at $u=-iy$, with $X=\int_0^yh(iv)(y-v)^{-1/2}dv$, we get $\mathcal N(-iy)=\mathcal G(-iy)+k\,e^{3\pi i/4}X$ and, by (a) in the form $h(i/v)=-v^{3/2}\rho\,h(iv)$, $\mathcal G(-i/y)=-i\,k\,e^{-\pi i/4}y^{1/2}\rho X$; so $c(u)\rho\,\mathcal G(-1/u)=-k\,e^{3\pi i/4}X$. Uniqueness is the proof of Proposition \ref{prop:X}: the difference $D$ of two solutions satisfies $D=c(u)c(-1/u)D=-D$.

(ii) is the proof of Corollary \ref{cor:B}, which used only that the three factors of the substitution $w=-1/w'$ are those of the proof of Theorem \ref{thm:period}; these follow from (a).
\end{proof}

\begin{remark}\label{rem:principle}
(a) \emph{Linearity.} For fixed $h$ and $\rho$ the solution below the axis is linear in $k$, and a solution of the homogeneous law has the solution $0$ below the axis. So relations between solutions of such laws that hold up to modular forms hold below the axis without the modular forms.

(b) \emph{The literature.} That the mock theta functions of the order $3$ and, more generally, mock modular forms of the weight $\frac12$ given by Rademacher sums continue to the lower half-plane as Eichler integrals of their shadows is proved by Rhoades \cite[Theorem 1.1]{Rh} and by Cheng, Chun, Ferrari, Gukov and Harrison \cite[Theorem 6]{CCFGH}; there the continuation is a series that converges in both half-planes. The uniqueness below the axis is the argument of \cite{CDS2} (Remark \ref{rem:CDS}). Proposition \ref{prop:principle} puts the two together for a law whose remainder is a period integral: the solution below the axis is the Eichler integral of the same differential. We have not found it stated in this form.

(c) In the notation of the proposition, Corollaries \ref{cor:A}, \ref{cor:B} are the case $h=\hat g$, $\rho=\cS$, $k=\kappa_0$.
\end{remark}

\section{The kernel integrals of the type $y=-q$ as a period integral}\label{sec:M}

From here on $x$ is the modulus of the functions $\psi_0,\psi_1,f_0,f_1$, and
\[
q=e^{2\pi ix},\qquad Q=1/q,\qquad p=e^{-\pi i/x},\qquad t=-2\pi ix,\qquad c_0(x)=\frac{e^{\pi i/4}}{\sqrt{2x}}
\]
(principal root). The function $c_0$ is holomorphic on the cut plane, and $c_0=(\pi/t)^{1/2}$ for $x\in\HH$. Let $J_0=\bigl(\begin{smallmatrix}0&-1\\1&0\end{smallmatrix}\bigr)$ (in this section and the following ones $J_0$ is this matrix; the integral $J_0(v)$ of Section \ref{sec:setting} does not occur again). We have $J_0\cS=-\cS J_0$, because $\cS$ is symmetric with the trace $0$; so $(\cS J_0)^2=1$ and $J_0\,\cS\,J_0=\cS$.

The kernel integrals of the type $y=-q$ are those of \cite[Theorem 2.6]{I},
\[
M(x)=\begin{pmatrix}M_1\\M_0\end{pmatrix},\qquad M_1=2i\,q^{11/60}\,P\,J(1/b),\quad M_0=2i\,q^{29/60}\,P\,J(b+1/b),
\]
with $b=\sqrt x$, the kernel integral $J$ and the factor $P$ of \cite[(2.2), (2.3)]{I}. By \cite[Proposition 4.2]{II}, $M$ is holomorphic on the cut plane. For the theta pair $g^{AB}$ let, with the conventions of Section \ref{sec:principle},
\[
\Pi(\tau')=\int_0^{i\infty}g^{AB}(z)\,(z+\tau')^{-1/2}\,dz\qquad(\tau'\in\C\setminus(-\infty,0]),
\]
and for $\im\tau'<0$
\[
E(\tau')=\int_{-\tau'}^{-\tau'+i\infty}g^{AB}(z)\,(z+\tau')^{-1/2}\,dz,\qquad Y(\tau')=\int_0^{-\tau'}g^{AB}(z)\,(z+\tau')^{-1/2}\,dz,
\]
$Y$ along the straight segment, with principal roots (there $z+\tau'=(1-\lambda)\tau'$, $0\le\lambda\le1$). Finally
\[
\Theta^{AB}(\tau')=\sum_{n\ge1}\chi^{AB}(n)\,e^{-\pi in^2\tau'/120}=\begin{pmatrix}\Theta_A\\-\Theta_B\end{pmatrix}(\tau')\qquad(\im\tau'<0),
\]
so that
\begin{equation}\label{eq:ThAB}
\begin{aligned}
\Theta_A(4x)&=Q^{1/60}A(Q^2),&\Theta_B(4x)&=Q^{49/60}B(Q^2),\\
\Theta_A(-1/x)&=p^{-1/120}A(1/p),&\Theta_B(-1/x)&=p^{-49/120}B(1/p).
\end{aligned}
\end{equation}

\begin{lemma}\label{lem:gAB}
For $z\in\HH$: $g^{AB}(z)=(-iz/2)^{-3/2}\,\cS J_0\;g^{AB}(-4/z)$. In particular $g^{AB}$ is exponentially small at the cusp $0$ in every sector $\delta\le\arg z\le\pi-\delta$.
\end{lemma}

\begin{proof}
Lemma \ref{lem:theta} (i) for the two components of $c=\chi^{AB}$, which has the period $60$. Then $\check c(m)=\frac{-i}{\sqrt{120}}(1+(-1)^m)\sum_{a\bmod60}c(a)e^{2\pi ima/120}$ vanishes for odd $m$, and for $m=2m'$ it is $\sqrt2\,\cS J_0\,\chi^{AB}(m')$ by the finite identity
\begin{equation}\label{eq:F3}
\frac{-i}{\sqrt{60}}\sum_{a\bmod60}\chi^{AB}(a)\,e^{2\pi ima/60}=\cS J_0\,\chi^{AB}(m)\qquad(m\bmod60),
\end{equation}
which is verified by exact computation (Section \ref{sec:comp}). So
\[
F_{\check c}(w)=\sum_{m'\ge1}2m'\,\check c(2m')\,e^{4\pi im'^2w/120}=2\sqrt2\,\cS J_0\,g^{AB}(4w),
\]
and $g^{AB}(z)=(-iz)^{-3/2}\,2\sqrt2\,\cS J_0\,g^{AB}(-4/z)$.
\end{proof}

\begin{lemma}\label{lem:M4x}
\textup{(i)} For $\im x>0$: $c_0(x)\,\cS\,\Pi(-1/x)=J_0\,\Pi(4x)$.

\textup{(ii)} For all $x$ in the cut plane: $M(x)=2\kappa_0\,J_0\,\Pi(4x)$.

\textup{(iii)} For $\im x<0$: $\Pi(4x)=E(4x)+Y(4x)$, with $2\kappa_0\,E=\Theta^{AB}$ and
\[
2\kappa_0\,J_0\,Y(4x)=c_0(x)\,\cS\,\Theta^{AB}(-1/x).
\]
Hence $M(x)=\bigl(\Theta_B(4x),\Theta_A(4x)\bigr)^{\!\top}+c_0(x)\,\cS\,\Theta^{AB}(-1/x)$ for $\im x<0$.
\end{lemma}

So in the variable $4x$ the two kernel integrals of the type $y=-q$ are the period integral of the theta pair of the characters $\chi_A$, $\chi_B$, on the whole cut plane.

\begin{proof}
(i) Both sides are holomorphic on the upper half-plane; take $x=iy$, $y>0$. With $z=iv$, $\Pi(i/y)=e^{\pi i/4}\int_0^\infty g^{AB}(iv)(v+1/y)^{-1/2}dv$. By Lemma \ref{lem:gAB}, $g^{AB}(iv)=(v/2)^{-3/2}\cS J_0\,g^{AB}(4i/v)$. With $s=4/v$ we have $v+1/y=(s+4y)/(sy)$ and $dv=-4s^{-2}ds$, and the powers of $s$ cancel:
\[
\Pi(i/y)=\sqrt2\,y^{1/2}\,\cS J_0\;e^{\pi i/4}\int_0^\infty g^{AB}(is)\,(s+4y)^{-1/2}\,ds=\sqrt2\,y^{1/2}\,\cS J_0\,\Pi(4iy).
\]
With $c_0(iy)=(2y)^{-1/2}$ and $\cS\cdot\cS J_0=J_0$ this is (i).

(ii) For $\im x>0$: $M=(60t/\pi)^{1/2}\mathbf L(10t)$ by \cite[Theorem 2.6 (iii)]{I}, and by Corollary \ref{cor:C} at $\alpha=10t$, where $20\pi i/\alpha=-1/x$, $\mathbf L(10t)=\frac{\pi e^{-\pi i/4}}{60\sqrt2\,t}\,\cS\,\Pi(-1/x)$. Since $(60t/\pi)^{1/2}\frac\pi{60\sqrt2\,t}=(\pi/t)^{1/2}/\sqrt{120}$, this is $M=2\kappa_0c_0\,\cS\,\Pi(-1/x)=2\kappa_0J_0\Pi(4x)$ by (i). Both $M$ and $\Pi(4x)$ are holomorphic on the cut plane.

(iii) Let $\tau'=4x$, $\im\tau'<0$. The ray of $\Pi$ passes to the right of $-\tau'$; move it to the path $0\to-\tau'\to-\tau'+i\infty$. The cut of the integrand is the half-line from $-\tau'$ to the left, which lies on the other side of this path; the integrand is exponentially small at $0$ in the sector between the ray and the segment (Lemma \ref{lem:gAB}), has an integrable singularity at $-\tau'$, and decays at $i\infty$. So $\Pi=E+Y$. Term by term, as in Lemma \ref{lem:LZ} (i), $E(\tau')=e^{\pi i/4}\sqrt{120}\;\Theta^{AB}(\tau')$, that is $2\kappa_0E=\Theta^{AB}$.

For the last identity both sides are holomorphic on the lower half-plane; take $x=-iy$, $y>0$. Then $-4x=4iy$, and on $z=iv$, $0<v<4y$, the root is $(z+4x)^{-1/2}=e^{\pi i/4}(4y-v)^{-1/2}$, so $Y(4x)=i\,e^{\pi i/4}\int_0^{4y}g^{AB}(iv)(4y-v)^{-1/2}dv$. By Lemma \ref{lem:gAB} and with $s=4/v$, where $4y-v=4y\,(s-1/y)/s$,
\begin{align*}
\int_0^{4y}g^{AB}(iv)\,(4y-v)^{-1/2}\,dv&=(2y)^{-1/2}\,\cS J_0\int_{1/y}^\infty g^{AB}(is)\,(s-1/y)^{-1/2}\,ds\\
&=(2y)^{-1/2}\sqrt{120}\;\cS J_0\,\Theta^{AB}(-i/y),
\end{align*}
the last step term by term. Since $2\kappa_0\,e^{\pi i/4}\sqrt{120}=1$, $c_0(-iy)=i\,(2y)^{-1/2}$ and $J_0\cS J_0=\cS$, this gives $2\kappa_0J_0Y(4x)=c_0(x)\,\cS\,\Theta^{AB}(-1/x)$. The formula for $M$ follows with (ii) and $J_0\Theta^{AB}=(\Theta_B,\Theta_A)^{\top}$.
\end{proof}

\begin{remark}\label{rem:sheets}
By (i) and (ii), above the axis $M(x)=2\kappa_0c_0(x)\,\cS\,\Pi(-1/x)$ as well: the kernel integrals are also the period integral at the point $-1/x$, which is the form in which the Mordell integrals give it. In that variable the continuation across the positive real axis in $x$ does not stay on the first sheet: $-1/x$ crosses the negative real axis, the cut of $\Pi$. On the second sheet the root has the other sign on the segment from $0$ to $1/x$, so that $M(x)=2\kappa_0c_0\,\cS\,[E-Y](-1/x)$ below the axis. The two descriptions agree by (iii): the first sheet at $4x$ is the second sheet at $-1/x$. We use the variable $4x$ only.
\end{remark}

\section{The pair $\chi_0$, $\chi_1$}\label{sec:chi}

Let $\chi_0(q)=\sum_{n\ge0}q^n/(q^{n+1};q)_n$ and $\chi_1(q)=\sum_{n\ge0}q^n/(q^{n+1};q)_{n+1}$. In this section $u$ is the modular variable, $\mathfrak q=e^{2\pi iu}$, $\mathfrak Q=1/\mathfrak q$, and
\[
\Xi(u)=\begin{pmatrix}\mathfrak q^{71/120}\,\chi_1(\mathfrak q)\\[2pt]\mathfrak q^{-1/120}\,(\chi_0(\mathfrak q)-2)\end{pmatrix}\qquad(\im u>0).
\]
The transformation law of $\chi_0,\chi_1$ from the survey of Gordon and McIntosh \cite[p.~118]{GM}, which we quote from \cite[(5), (6a), (6b)]{CDS} as in \cite[Section 11.5]{I} (it agrees with \cite[(153)]{CDS2}), reads in this notation, with $u=2x$,
\begin{equation}\label{eq:chilaw}
\Xi(u)=c(u)\,\cS J_0\,\Xi(-1/u)+N_\chi(u),\qquad N_\chi(u)=-\bigl(135t/\pi\bigr)^{1/2}\,\mathbf L(10t)\qquad(\im u>0),
\end{equation}
where $\cS J_0=\frac2{\sqrt5}\bigl(\begin{smallmatrix}s_1&-s_2\\-s_2&-s_1\end{smallmatrix}\bigr)$ and $t=-\pi iu$.

\begin{theorem}\label{thm:chi}
\textup{(i)} $N_\chi(u)=-3\kappa_0\,J_0\,\Pi(2u)$; so $N_\chi$ continues to a holomorphic function on the cut plane, and it is the period integral of Section \ref{sec:principle} for
\[
h(w)=J_0\,g^{AB}(2w)=\sum_{n\ge1}n\begin{pmatrix}\chi_B(n)\\\chi_A(n)\end{pmatrix}e^{2\pi in^2w/120},\qquad\rho=\cS J_0,\qquad k=-3\sqrt2\,\kappa_0 .
\]
\textup{(ii)} For $\im u<0$ the continued law $G(u)=c(u)\,\cS J_0\,G(-1/u)+N_\chi(u)$ has exactly one solution,
\[
\Xi^\circ(u)=-\tfrac32\begin{pmatrix}\Theta_B(2u)\\\Theta_A(2u)\end{pmatrix}=-\tfrac32\begin{pmatrix}\mathfrak Q^{49/120}\,B(\mathfrak Q)\\\mathfrak Q^{1/120}\,A(\mathfrak Q)\end{pmatrix}.
\]
In terms of the functions: $\chi_0(\mathfrak q)-2$ becomes $-\frac32A(\mathfrak Q)$, and $\chi_1(\mathfrak q)$ becomes $-\frac32\,\mathfrak Q\,B(\mathfrak Q)$.

\textup{(iii)} For $\im u>0$ the function $\Xi(u)-k\int_{-\bar u}^{i\infty}h(w)(w+u)^{-1/2}dw$ satisfies the homogeneous law.
\end{theorem}

\begin{proof}
(i) By Corollary \ref{cor:C} at $\alpha=10t$, as in the proof of Lemma \ref{lem:M4x} (ii), $(135t/\pi)^{1/2}\mathbf L(10t)=\frac32\cdot2\kappa_0c_0(x)\,\cS\,\Pi(-1/x)$, and this is $3\kappa_0J_0\Pi(4x)$ by Lemma \ref{lem:M4x} (i). With $z=2w$, $\Pi(2u)=\sqrt2\int_0^{i\infty}g^{AB}(2w)(w+u)^{-1/2}dw$. The law (a) of $h$: by Lemma \ref{lem:gAB} at $z=2w$, $g^{AB}(-2/w)=(-iw)^{3/2}\cS J_0\,g^{AB}(2w)$, so $h(-1/w)=(-iw)^{3/2}J_0\cS J_0\,g^{AB}(2w)=(-iw)^{3/2}\cS\,g^{AB}(2w)=-(-iw)^{3/2}\,\cS J_0\,h(w)$.

(ii) Proposition \ref{prop:principle} (i). Term by term $\int_{-u}^{-u+i\infty}e^{2\pi in^2w/120}(w+u)^{-1/2}dw=\mathfrak Q^{n^2/120}e^{\pi i/4}\sqrt{60}/n$, and $k\,e^{\pi i/4}\sqrt{60}=-\frac32$. (iii) is Proposition \ref{prop:principle} (ii).
\end{proof}

\begin{remark}\label{rem:chi}
(a) Part (ii) is the theorem of Costin, Dunne and Saraeb \cite[Theorems 3.25, 3.28 (2)]{CDS2}: their vector is $\bigl(-\frac23(\chi_0-2),-\frac23Q\chi_1\bigr)$ \cite[(49)]{CDS2}, in the normalisation of \cite[(5.30), (5.31)]{ACDGO}, and its unique partner outside the disc is the pair of the false theta functions $A$, $B$. So the constant $-\frac32$ and the $2$ are theirs. Part (i) corresponds to \cite[Lemmas 2.9, 2.10]{CDS2}, where the Mordell integrals of this law are written as a period integral of a theta vector of the weight $\frac32$ with the characters $\chi_A$, $\chi_B$; we have obtained (i) from Corollary \ref{cor:C} and have not compared the two forms (Remark \ref{rem:known} (b)). Part (iii), which says that $h$ is the shadow of the pair, is then a formal consequence. It is not stated in \cite{CDS2}, and Zwegers' thesis does not treat this pair \cite[Section 4.5]{Zw}; we do not claim it as new.

(b) \emph{Why $\frac32$.} By Watson's relations (Section \ref{sec:ten}), $\chi_0-2=2(F_0-1)-\varphi_0(-q)$, and the shadows of $F_0-1$ and of $-\varphi_0(-q)$ are equal \cite[Proposition 4.14]{Zw}; so the shadow of $\chi_0-2$ is three times that of $F_0-1$.

(c) \emph{The series outside the disc is another thing.} The defining series of $\chi_0$ and $\chi_1$ converge for $|q|>1$ as well. Term by term, for $|q|<1$,
\[
\chi_0(1/q)=\sum_{n\ge0}\frac{(-1)^n\,q^{n(3n-1)/2}}{(q^{n+1};q)_n},\qquad\chi_1(1/q)=-q\sum_{n\ge0}\frac{(-1)^n\,q^{3n(n+1)/2}}{(q^{n+1};q)_{n+1}},
\]
and by a result of Hikami \cite[Proposition 1]{H} the two sums are $2-A(q)$ and $B(q)$. So the series give $\chi_0-2\mapsto-A(Q)$ and $\chi_1\mapsto-Q\,B(Q)$, which is $\frac23$ of the values of (ii). A $q$-hypergeometric series can have several continuations to the outside, one for each of its representations; the continued law has one solution.
\end{remark}

\section{The other eight functions}\label{sec:ten}

For the pairs $(\varphi_0,\varphi_1)$ and $(\chi_0,\chi_1)$ the object below the axis is the unique solution of a law of the pair into itself. For $\psi_0,\psi_1$, $f_0,f_1$ and $F_0,F_1$ there is no such law: by \cite[Theorem 2.6 (ii)]{I} the four functions of the nome $q$ are expressed by the kernel integrals $M$ and by other functions, of the nome $p$. In vector form, for $x\in\HH$,
\begin{equation}\label{eq:family}
\widehat\Psi(x)=-M(x)+2c_0(x)\,\cS\,\widehat\Phi(x),\qquad\hat f(x)=M(x)+2c_0(x)\,\cS\,\widehat F(x),
\end{equation}
with
\begin{align*}
\widehat\Psi&=\begin{pmatrix}2q^{11/60}\psi_1(q)\\2q^{-1/60}\psi_0(q)\end{pmatrix},&\widehat\Phi&=\begin{pmatrix}p^{-1/120}\varphi_0(-p)\\p^{-49/120}\varphi_1(-p)\end{pmatrix},\\
\hat f&=\begin{pmatrix}q^{11/60}f_1(q)\\q^{-1/60}f_0(q)\end{pmatrix},&\widehat F&=\begin{pmatrix}p^{-1/120}(F_0(p)-1)\\-p^{71/120}F_1(p)\end{pmatrix}.
\end{align*}
Here $M$ is holomorphic across the positive real axis. So the formulas \eqref{eq:family} have a meaning below the axis as soon as the functions of the nome $p$ have one, and we take them as the definition.

\begin{definition}\label{def:other}
For $|q|>1$, with $Q=1/q$:
\begin{itemize}
\item[(a)] $\varphi_0^\circ(-q)=\frac12A(Q)$ and $\varphi_1^\circ(-q)=-\frac12B(Q)$ (Corollary \ref{cor:A} and Remark \ref{rem:picture}); $(\chi_0-2)^\circ(q)=-\frac32A(Q)$ and $\chi_1^\circ(q)=-\frac32Q\,B(Q)$ (Theorem \ref{thm:chi}).
\item[(b)] $F_0^\circ$, $F_1^\circ$ are defined by the left column of Watson's relations \cite[Section 11.5]{I}, $\chi_0=2F_0-\varphi_0(-q)$ and $q\chi_1=2qF_1+\varphi_1(-q)$: $\ (F_0-1)^\circ(q)=-\frac12A(Q)$, $F_1^\circ(q)=-\frac12Q\,B(Q)$.
\item[(c)] For $\im x<0$, $\widehat\Psi^\circ(x)$ and $\hat f^\circ(x)$ are the right sides of \eqref{eq:family}, with the continued $M$ and with $\widehat\Phi$, $\widehat F$ replaced by
\begin{align*}
\widehat\Phi^\circ(x)&=\begin{pmatrix}p^{-1/120}\varphi_0^\circ(-p)\\p^{-49/120}\varphi_1^\circ(-p)\end{pmatrix}=\tfrac12\,\Theta^{AB}(-1/x),\\
\widehat F^\circ(x)&=\begin{pmatrix}p^{-1/120}(F_0-1)^\circ(p)\\-p^{71/120}F_1^\circ(p)\end{pmatrix}=-\tfrac12\,\Theta^{AB}(-1/x)
\end{align*}
(by \eqref{eq:ThAB}; note that $|p|>1$ for $\im x<0$). The functions $\psi_j^\circ$, $f_j^\circ$ are defined from them by the prefactors of $\widehat\Psi$ and $\hat f$.
\end{itemize}
\end{definition}

\begin{theorem}\label{thm:ten}
For $\im x<0$:
\[
\widehat\Psi^\circ(x)=-\begin{pmatrix}\Theta_B(4x)\\\Theta_A(4x)\end{pmatrix}=-2\kappa_0\,J_0\,E(4x),\qquad\hat f^\circ(x)=+\begin{pmatrix}\Theta_B(4x)\\\Theta_A(4x)\end{pmatrix}=2\kappa_0\,J_0\,E(4x).
\]
That is: $\psi_0^\circ=-\frac12A(Q^2)$, $\psi_1^\circ=-\frac12Q\,B(Q^2)$, $f_0^\circ=A(Q^2)$, $f_1^\circ=Q\,B(Q^2)$. So the continued formulas of the family are the Eichler integrals, in the variable $4x$, of the differential whose period integral is $\mp M$ (Lemma \ref{lem:M4x} (ii)).

All four of Watson's relations \cite[Section 11.5]{I}, and with them \cite[(11.6)]{I}, hold for the functions of Definition \ref{def:other}, as identities between functions of $q$ on $|q|>1$.
\end{theorem}

\begin{table}[ht]
\centering
\begin{tabular}{llcll}
\toprule
function&below the axis&&function&below the axis\\
\midrule
$\varphi_0(-q)$&$\frac12A(Q)$&&$\varphi_1(-q)$&$-\frac12B(Q)$\\[2pt]
$F_0(q)-1$&$-\frac12A(Q)$&&$F_1(q)$&$-\frac12Q\,B(Q)$\\[2pt]
$\chi_0(q)-2$&$-\frac32A(Q)$&&$\chi_1(q)$&$-\frac32Q\,B(Q)$\\[2pt]
$\psi_0(q)$&$-\frac12A(Q^2)$&&$\psi_1(q)$&$-\frac12Q\,B(Q^2)$\\[2pt]
$f_0(q)$&$A(Q^2)$&&$f_1(q)$&$Q\,B(Q^2)$\\
\bottomrule
\end{tabular}
\caption{The ten functions of the fifth order below the axis ($Q=1/q$, $|Q|<1$). Rows 1 and 3: the unique solution of the continued law of the pair. Rows 2, 4 and 5 are definitions (Remark \ref{rem:status}): rows 4 and 5 by the continued formulas of the family (Theorem \ref{thm:ten}), row 2 by Watson's relations.}\label{tab:ten}
\end{table}

\begin{proof}
By Lemma \ref{lem:M4x} (iii), $M(x)=(\Theta_B,\Theta_A)^{\top}(4x)+c_0(x)\,\cS\,\Theta^{AB}(-1/x)$. So
\begin{align*}
\widehat\Psi^\circ&=-M+c_0\,\cS\,\Theta^{AB}(-1/x)=-(\Theta_B,\Theta_A)^{\top}(4x),\\
\hat f^\circ&=M-c_0\,\cS\,\Theta^{AB}(-1/x)=(\Theta_B,\Theta_A)^{\top}(4x),
\end{align*}
and $(\Theta_B,\Theta_A)^{\top}=J_0\Theta^{AB}=2\kappa_0J_0E$. With \eqref{eq:ThAB}: $2q^{-1/60}\psi_0^\circ=-Q^{1/60}A(Q^2)$, $2q^{11/60}\psi_1^\circ=-Q^{49/60}B(Q^2)$, and the same for $f$ without the factor $-\frac12$.

Watson's relations. The left column holds by Definition \ref{def:other} (b). In the right column, $f_0(-q)+2F_0(q^2)-2=\varphi_0(-q^2)+\psi_0(-q)$ becomes $A(Q^2)-A(Q^2)=\frac12A(Q^2)-\frac12A(Q^2)$, and $f_1(-q)-2qF_1(q^2)=q^{-1}\varphi_1(-q^2)+\psi_1(-q)$ becomes $-Q\,B(Q^2)+Q\,B(Q^2)=-\frac12Q\,B(Q^2)+\frac12Q\,B(Q^2)$. The relations \cite[(11.6)]{I}: $\psi_0^\circ-f_0^\circ=-\frac32A(Q^2)=(\chi_0-2)^\circ(q^2)$ and $\psi_1^\circ-f_1^\circ=-\frac32Q\,B(Q^2)=q\,\chi_1^\circ(q^2)$.
\end{proof}

\begin{remark}[the status of the ten entries]\label{rem:status}
(a) Only rows 1 and 3 of Table \ref{tab:ten} are continuations in a sense that does not depend on a choice: there a law of the pair into itself continues, and its solution below the axis is unique. For $f_0,f_1,\psi_0,\psi_1$ the entries are the values of the formulas \eqref{eq:family} of the family below the axis, and for $F_0,F_1$ they are defined by linearity. This is a definition. In particular it does not say that the series of these functions, or their decompositions with Mordell integrals, continue: Adams, Costin, Dunne, Gukov and \"Oner show that the decompositions of the pairs $(f_0,f_1)$ and $(\psi_0,\psi_1)$ do not cross the natural boundary in their sense, and that among the pairs of the order $5$ only $(\chi_0,\chi_1)$ does \cite[Section 5.4]{ACDGO}; compare \cite[Appendix C]{CDS}.

(b) What Theorem \ref{thm:ten} proves is that the definitions agree: the formula of the family below the axis, with its state integrals continued, gives the Eichler integral that belongs to the kernel integral (in the sense of Proposition \ref{prop:principle}, in the variable $4x$), and the relations between the ten functions hold below the axis. The second statement shows Remark \ref{rem:principle} (a) at work: in the right column of Watson's relations both sides are equal to a modular form (in \cite{AG} they are $\vartheta_4(0,q)\,\mathsf G(q)$ and $\vartheta_4(0,q)\,\mathsf H(q)$), and below the axis both sides are $0$.

(c) \emph{The multiplicities.} In units of $\frac12A$ the five functions $\varphi_0(-q)$, $F_0-1$, $\chi_0-2$ (at $Q$) and $\psi_0$, $f_0$ (at $Q^2$) have the entries $1,-1,-3$ and $-1,2$.
\end{remark}

\section{Below the axis: Faddeev's function, a line, and a Mordell integral}\label{sec:below}

We turn to the family itself. In Sections \ref{sec:below}--\ref{sec:meaning}, $\im x<0$; $b=\sqrt x$ with $-\pi/2<\arg b<0$; and
\[
Q=1/q=e^{-2\pi ix},\qquad\mathsf P=1/p=e^{\pi i/x},
\]
both of modulus less than $1$, with the powers $Q^\alpha=e^{-2\pi ix\alpha}$, $\mathsf P^\alpha=e^{\pi i\alpha/x}$. (The sans-serif letter distinguishes the nome from the factor $P$ of \cite[(2.3)]{I}, which does not occur in these sections.) A point of the family is a triple $(a,c_0,x)$ as in \cite[Section 9]{II}, with
\[
z=e^{2\pi ia},\quad y=-q\,e^{2\pi ic_0},\quad\kappa=c_0+\tfrac x2,\quad a_1=a-c_0,\quad z_1=e^{2\pi ia_1},\quad\tilde w=e^{2\pi ic_0/x};
\]
the type $y=-q$ of \cite{I} is $c_0=0$, where $a_1=a$ and $\tilde w=1$. The integrals are those of \cite{II}: the state integral $I(u)$, holomorphic on the cut plane \cite[Proposition 4.2]{II}, and the kernel integral $J_0(v)=J_0(v;\tilde w)$ with the kernel $1/(1+e^{2\pi s/b}/\tilde w)$ over a line admissible for the strip $0$ \cite[(9.3), Lemma 9.1]{II}; for $c_0=0$ it is $J$.

\subsection{Faddeev's function}
$\Phi_b=\Phi_{1/b}$, and $1/x$ lies in the upper half-plane, so the product \cite[(2.1)]{I} at the modulus $1/x$ gives, in the variable $s$ with $bs$ the argument of $\Phi_b$ and with $w=e^{2\pi s}$,
\begin{equation}\label{eq:phi}
\phi(s):=\frac1{\Phi_b(bs)}=\frac{(-Q^{1/2}e^{2\pi xs};Q)_\infty}{(-\mathsf Pw;\mathsf P^2)_\infty}.
\end{equation}
So below the axis the side of $q$ is in the numerator. With $u=a/b$ and $v=a_1/b$ the integrals are
\[
I(a/b)=b\int e^{-\pi ixs^2+2\pi as}\,\phi(s)\,ds,\qquad J_0(a_1/b)=b\int\frac{e^{-\pi ixs^2+2\pi a_1s}\,\phi(s)}{1+w/\tilde w}\,ds .
\]

\subsection{The line}
Let $\sigma=-i/(2x)$; then $\re\sigma>0$ and $x\sigma=-\frac i2$. Every complex number is $t\sigma+i\eta$ with real $t$, $\eta$; we call $\eta$ its \emph{height}; the height of $s$ is $-\re(xs)/\im x$. Let $L^*=\sigma\R$. On the line $L^*+i\eta$:
\begin{itemize}
\item $|e^{2\pi xs}|=e^{-2\pi\eta\im x}$ is constant, and $|e^{-\pi ixs^2}|=e^{-\pi\re\sigma\,t^2/2+O(|t|)}$ decays like a Gaussian;
\item $\mathsf P^\nu w=e^{2\pi(s-\nu\sigma)}$ for real $\nu$, so the translation by $\nu\sigma$ along the line multiplies $w$ by $\mathsf P^{-\nu}$.
\end{itemize}
The poles of $\phi$ are at $s=(2k+1)\sigma-i(m-\frac12)$ with $k\ge0$, $m\ge1$: the zeros of the denominator at the heights $\ge\frac12$ are cancelled by zeros of the numerator, which lie at $t$ odd and the heights $j+\frac12$, $j\ge0$. The poles of the kernel are at $s=i(n+\frac12)+ic_0/x$, $n\in\Z$, at the heights $n+\hat\kappa$, where
\[
\hat\kappa=\im\kappa/\im x .
\]
For $y=-q$ we have $\hat\kappa=\frac12$, and for $y=\mp q^{1/2}$, $\hat\kappa=0$.

\begin{lemma}[the turn of the line]\label{lem:turn}
\textup{(i)} For $\eta>-\frac12$ and all $a$: $\ I(a/b)=b\int_{L^*+i\eta}e^{-\pi ixs^2+2\pi as}\,\phi(s)\,ds$.

\textup{(ii)} For $\hat\kappa>-\frac12$, $\max(\hat\kappa-1,-\frac12)<\eta<\hat\kappa$ and all $a$: $\ J_0(a_1/b)=b\int_{L^*+i\eta}e^{-\pi ixs^2+2\pi a_1s}\,\phi(s)\,(1+w/\tilde w)^{-1}\,ds$.
\end{lemma}

Here $I$ and $J_0$ are the functions of \cite{II}, the continuations from the upper half-plane. The lines there have the directions $e^{-i\delta}$ with $0<\delta<\pi/2-|\arg b|$; the line $b\,(L^*+i\eta)$ has the direction $e^{-i\delta^*}$ with $\delta^*=\pi/2-|\arg b|$, the end point of this interval. The lemma says that the end point is allowed.

\begin{proof}
Let $p_0$ be the point of the height $\eta$ on the line of the kernel poles (in (ii)), or the point $i\eta$ (in (i)), and for small $\theta_1>0$ let $S$ be the double sector of the points $s=p_0+r\,e^{i\theta}\sigma$, $r\in\R$, $0\le\theta\le\theta_1$. Write $s=t\sigma+i\eta'$. On $S$:
\[
t-t(p_0)=r\,\bigl(\cos\theta+\sin\theta\,\tfrac{\re x}{|\im x|}\bigr),\qquad\eta'=\eta+\frac{r\sin\theta}{2|\im x|},\qquad|e^{2\pi xs}|=|e^{2\pi xp_0}|\,e^{\pi r\sin\theta}.
\]
For small $\theta_1$ the first has the sign of $r$.

\emph{No poles in $S$.} For $r>0$ the heights are $\ge\eta>-\frac12$. For $r<0$ only the finitely many columns $t=2k+1<t(p_0)$ matter, and the heights there are $\ge\eta-C\theta_1>-\frac12$ for small $\theta_1$. The kernel poles lie on the line $t=t(p_0)$, which $S$ meets in $p_0$ only, and $p_0$ lies strictly between the poles of the heights $\hat\kappa-1$ and $\hat\kappa$.

\emph{The bound for $r\ge0$.} From \eqref{eq:phi}, $\phi(s)=(1+Q^{1/2}e^{2\pi xs})\,\phi(s-i)$ and $\phi(s+2\sigma)=\phi(s)/(1+w/\mathsf P)$. Let $k$ be the integer part of $r\sin\theta/(2|\im x|)$ and $s'=s-ik$, of a height in $[\eta,\eta+1)$. Then $\phi(s)=\phi(s')\prod_{j<k}(1+Q^{j+1/2}e^{2\pi xs})$. On the half-strip of the heights in $[\eta,\eta+1]$ and $t\ge t(p_0)$, $\phi$ is bounded: it is continuous there, and $|\phi(s+2\sigma)|\le|\phi(s)|$ once $|w/\mathsf P|\ge2$, which holds for large $t$ because $|w|=e^{2\pi t\re\sigma}$. The product is at most $\prod_{j\ge0}(1+|Q|^{j+1/2}X)$ with $X=|e^{2\pi xs}|$, which is at most $C\,X^C\exp\bigl((\log X)^2/(2\log(1/|Q|))\bigr)$ for $X\ge1$. With $\log(1/|Q|)=2\pi|\im x|$,
\[
|\phi(s)|\le C\exp\Bigl(\frac{\pi r^2\sin^2\theta}{4|\im x|}+Cr\Bigr).
\]
\emph{The bound for $r\le0$.} There $|e^{2\pi xs}|\le|e^{2\pi xp_0}|$, so the numerator of $\phi$ is bounded; the denominator tends to $1$ for $t\to-\infty$, and on the remaining compact part $\phi$ is continuous. So $\phi$ is bounded.

\emph{The Gaussian.} On the ray of the angle $\theta$, $|e^{-\pi ixs^2}|=\exp\bigl(-\pi r^2(|\im x|\cos2\theta+\re x\sin2\theta)/(4|x|^2)+O(|r|)\bigr)$. For small $\theta_1$ this beats the bound for $\phi$, uniformly in $0\le\theta\le\theta_1$. The kernel is bounded on $S$: it is a function of $w$ with the limits $1$ and $0$ at the two ends, and $S$ stays away from its poles.

So the integrand is bounded on $S$ by a Gaussian in $r$ times $e^{C|r|}$, and by Cauchy's theorem the integrals along the rays $\theta=0$ and $\theta=\theta_1$ agree. The image under $s\mapsto bs$ of the line $\theta=\theta_1$ has the direction $e^{-i(\delta^*-\theta_1)}$, inside the interval. In (i) it is, for $\eta=0$, a line of \cite[Proposition 4.2]{II}; the lines $L^*+i\eta$ with $\eta>-\frac12$ give the same integral, by the bound on the half-strip. In (ii) it passes between the kernel poles $s_{-1}$ and $s_0$ of \cite[Section 9.2]{II}, and above the pole $-c_b$ of $1/\Phi_b$ for small $\theta_1$ because $\eta>-\frac12$: it is admissible for the strip $0$.
\end{proof}

\subsection{The Mordell integral}
For $c\in\C$ let
\[
\mu(c)=\int_\R\frac{e^{-\pi ixs^2+2\pi cs}}{1+e^{2\pi s}}\,ds,\qquad\gamma(c)=(ix)^{-1/2}\,e^{-\pi ic^2/x}=\int_\R e^{-\pi ixs^2+2\pi cs}\,ds ;
\]
$\mu$ is entire in $c$. Since $e^{2\pi cs}/(1+e^{2\pi s})=e^{2\pi(c-\frac12)s}/(2\cosh\pi s)$, it is the Mordell integral, $\mu(c)=\frac12h(\frac12-c;-x)$ in the notation $h(z;\tau)=\int_\R e^{\pi i\tau s^2-2\pi zs}/\cosh(\pi s)\,ds$ of Zwegers \cite[Definition 1.1]{Zw}; the second argument is the place where a Jacobi variable enters.

\begin{lemma}\label{lem:mu}
\textup{(i)} $\mu(c)+\mu(c+1)=\gamma(c)$.

\textup{(ii)} $\mu(c+x)=Q^{1/2}e^{-2\pi ic}\,\mu(c)+i\,Q^{3/8}e^{-\pi ic}$. Hence for $j\ge0$
\[
\mu(c+jx)=Q^{j^2/2}e^{-2\pi ijc}\,\mu(c)+\varepsilon_j(c),\qquad\varepsilon_j(c)=i\,Q^{3/8}e^{-\pi ic}\sum_{m=0}^{j-1}e^{-2\pi imc}\,Q^{(2jm+j-1-m-m^2)/2}.
\]
\textup{(iii)} For $k\ge0$: $\ \mu(c-k)=(-1)^k\mu(c)+\sum_{i=1}^k(-1)^{k-i}\gamma(c-i)$.

\textup{(iv)} For $-\frac12<\eta<\frac12$ and real $\nu$:
\[
\int_{L^*+i\eta}\frac{e^{-\pi ixs^2+2\pi cs}}{1+\mathsf P^\nu w}\,ds=\mathsf P^{\nu^2/4}\,e^{-\pi ic\nu/x}\,\mu\bigl(c-\tfrac\nu2\bigr).
\]
\textup{(v)} For real $0<c<1$: $\ \mu(c)=e^{-\pi i/4}\displaystyle\int_0^{i\infty}\vartheta_{c-\frac12}(z')\,(z'-x)^{-1/2}\,dz'$, with the theta function $\vartheta_c$ of Lemma \ref{lem:mordell}.
\end{lemma}

\begin{proof}
(i) The two kernels add up to $1$. (ii) The integrand $f_c$ satisfies $f_{c+x}(s)=e^{2\pi xs}f_c(s)=Q^{1/2}e^{-2\pi ic}f_c(s+i)$, and $\int_\R f_c(s+i)\,ds=\mu(c)-2\pi i\Res_{s=i/2}f_c=\mu(c)+i\,Q^{-1/8}e^{\pi ic}$. The formula for $\mu(c+jx)$ follows by induction, with $\varepsilon_{j+1}(c)=Q^{1/2+j}e^{-2\pi ic}\varepsilon_j(c)+i\,Q^{3/8+j/2}e^{-\pi ic}$. (iii) Induction with (i) in the form $\mu(c-1)=\gamma(c-1)-\mu(c)$.

(iv) First, $\mu(c)$ is also the integral of $f_c$ over $L^*+i\eta$: the poles of $f_c$ are the points $i(n+\frac12)$, the two lines pass between $-\frac i2$ and $\frac i2$, and $e^{-\pi ixs^2}$ decays in the sectors between them. Now substitute $s=s'+\nu\sigma$, which maps $L^*+i\eta$ to itself; $1+\mathsf P^\nu w=1+e^{2\pi s'}$, and with $x\sigma=-\frac i2$
\[
-\pi ix(s'+\nu\sigma)^2+2\pi c(s'+\nu\sigma)=-\pi ixs'^2+2\pi\bigl(c-\tfrac\nu2\bigr)s'+\frac{\pi i\nu^2}{4x}-\frac{\pi ic\nu}x .
\]
(v) $\mu(c)=\frac12\int_\R e^{\pi i(-x)s^2}\cosh(2\pi(c-\frac12)s)/\cosh(\pi s)\,ds$, and Lemma \ref{lem:mordell} at the point $-x$ of the upper half-plane (in the place of the $\sigma$ there).
\end{proof}

By (ii), (iii) and $\mu(0)=\mu(1)=\frac12\gamma(0)$, $\mu(a)$ is a finite sum of Gaussians for $a\in\Z+\Z x$, and for $a\in\frac12+\Z+\Z x$ it reduces to the classical Mordell integral $\mu(\frac12)=\frac12\int_\R e^{-\pi ixs^2}/\cosh(\pi s)\,ds$. In (v) the point $-x$ lies above the axis: these period integrals are on their own mock side.

\section{The state integrals and the kernel integrals below the axis}\label{sec:T37}

\subsection{The series}
Let $e_j=Q^{j^2/2}/(Q;Q)_j$, so that $(-Q^{1/2}X;Q)_\infty=\sum_{j\ge0}e_jX^j$ (Euler), and
\[
N_Q(v)=\sum_{j\ge0}\frac{Q^{j^2}\,v^j}{(Q;Q)_j},
\]
the Rogers--Ramanujan sum with a variable; $N_Q(1)=G(Q)$ and $N_Q(Q)=H(Q)$ are the Rogers--Ramanujan functions. On the side of $\mathsf P$ let
\begin{gather*}
r_0=\frac1{(\mathsf P\tilde w;\mathsf P^2)_\infty},\qquad r_k=\frac{(-1)^{k+1}\,\tilde w\,\mathsf P^{k^2+3k+1}}{(\mathsf P^2;\mathsf P^2)_\infty(\mathsf P^2;\mathsf P^2)_k\,(1-\tilde w\,\mathsf P^{2k+1})},\\
r''_k=\frac{(-1)^k\,\mathsf P^{k^2+k}}{(\mathsf P^2;\mathsf P^2)_\infty(\mathsf P^2;\mathsf P^2)_k}\qquad(k\ge0),
\end{gather*}
and for a sequence $r=(r_k)$ or $r''=(r''_k)$
\begin{align*}
C[r](a)&=\sum_{k\ge0}(-1)^k\,r_k\,\mathsf P^{(k+\frac12)^2}\,e^{-2\pi ia(k+\frac12)/x},\\
E[r](a)&=\sum_{k\ge1}r_k\,\mathsf P^{(k+\frac12)^2}\,e^{-2\pi ia(k+\frac12)/x}\sum_{i=1}^k(-1)^{k-i}\,\gamma\bigl(a-\tfrac12-i\bigr).
\end{align*}
We write $C_{\tilde w}=C[r]$, $E_{\tilde w}=E[r]$, $C''=C[r'']$, $E''=E[r'']$. Explicitly
\begin{align*}
C''(a)&=\frac{\mathsf P^{1/4}e^{-\pi ia/x}}{(\mathsf P^2;\mathsf P^2)_\infty}\sum_{k\ge0}\frac{\mathsf P^{2k^2+2k}\,e^{-2\pi iak/x}}{(\mathsf P^2;\mathsf P^2)_k},\\
C_{\tilde w}(a)&=-\frac{\tilde w\,\mathsf P^{5/4}e^{-\pi ia/x}}{(\mathsf P^2;\mathsf P^2)_\infty}\sum_{k\ge0}\frac{\mathsf P^{2k^2+4k}\,e^{-2\pi iak/x}}{(\mathsf P^2;\mathsf P^2)_k\,(1-\tilde w\,\mathsf P^{2k+1})} ;
\end{align*}
$C''$ is a sum of the Rogers--Ramanujan type in $\mathsf P^2$ with the Jacobi variable $e^{-2\pi ia/x}$, and $C_{\tilde w}$ has in addition the denominators $1-\tilde w\mathsf P^{2k+1}$. On the side of $Q$ let
\begin{align*}
\mathcal Q_0^{c_0}(a)&=i\,Q^{3/8}e^{-\pi ia}\sum_{j>m\ge0}e_j\,e^{2\pi ijc_0}\,z^{-m}\,Q^{(2jm+j-1-m-m^2)/2},\\
\mathcal Q_1(a)&=-Q^{3/8}e^{-\pi ia}\sum_{j>m\ge0}(-1)^j\,e_j\,(-z)^{-m}\,Q^{(2jm+j-1-m-m^2)/2}.
\end{align*}
With $e_j$ the exponent of $Q$ is $(j^2+2jm-m^2+j-m-1)/2$: an indefinite quadratic form on the cone $j>m\ge0$. All these series converge absolutely for every $a$.

\subsection{The theorem}

\begin{theorem}\label{thm:below}
Let $\im x<0$ and $a\in\C$.

\textup{(i)} \emph{The state integral.}
\[
I(a/b)=b\,\Bigl\{N_Q(1/z)\,\bigl[C''(a)\,\mu(a-\tfrac12)+E''(a)\bigr]+C''(a)\,\mathcal Q_1(a)\Bigr\}.
\]
\textup{(ii)} \emph{The kernel integral.} Let $-\frac12<\hat\kappa<\frac32$ and $\tilde w\,\mathsf P^{2k+1}\ne1$ for all $k\ge0$. With $\hat r_0=r_0\,e^{\pi ic_0^2/x+2\pi ia_1c_0/x}$,
\[
J_0(a_1/b)=b\,\Bigl\{N_Q(1/z_1)\,\bigl[\hat r_0\,\mu(a)+C_{\tilde w}(a_1)\,\mu(a_1-\tfrac12)+E_{\tilde w}(a_1)\bigr]+\hat r_0\,\mathcal Q_0^{c_0}(a)+C_{\tilde w}(a_1)\,\mathcal Q_1(a_1)\Bigr\}.
\]
In particular for $y=-q$ ($c_0=0$), with $r_0=1/(\mathsf P;\mathsf P^2)_\infty$ and $C=C_1$, $E=E_1$, $\mathcal Q_0=\mathcal Q_0^0$:
\[
J(a/b)=b\,\Bigl\{N_Q(1/z)\,\bigl[r_0\,\mu(a)+C(a)\,\mu(a-\tfrac12)+E(a)\bigr]+r_0\,\mathcal Q_0(a)+C(a)\,\mathcal Q_1(a)\Bigr\}.
\]
\end{theorem}

So below the axis every entry of the matrix of state integrals of the family is explicit: a Rogers--Ramanujan sum in $Q$ with the Jacobi variable $1/z_1$, times series in $\mathsf P$, times Mordell integrals whose second argument is a Jacobi variable ($z$ for $\mu(a)$, and $z_1=-zq/y$ for $\mu(a_1-\frac12)$), plus explicit series. The structure is bilinear, as for the state integrals above the axis: three functions on the side of $Q$, namely $N_Q(1/z_1)$, $\mathcal Q_0^{c_0}$, $\mathcal Q_1$, against three on the side of $\mathsf P$.

\begin{proof}
\emph{Step 1: Euler's series.} Choose $\eta$ with $\max(\hat\kappa-1,-\frac12)<\eta<\min(\hat\kappa,\frac12)$ in (ii), and $\eta=0$ in (i). By Lemma \ref{lem:turn} the integrals are those along $L^*+i\eta$. There $|e^{2\pi xs}|$ is constant, so the series $\sum_je_je^{2\pi jxs}$ of the numerator of $\phi$ is dominated by a convergent series of constants; the rest of the integrand is bounded by a Gaussian times an exponential (there is no pole on the line, and $1/((1+w/\tilde w)(-\mathsf Pw;\mathsf P^2)_\infty)$ has finite limits at both ends). So the sum can be integrated term by term:
\[
J_0(a_1/b)=b\sum_{j\ge0}e_j\,\mathcal K(a_1+jx),\qquad\mathcal K(c)=\int_{L^*+i\eta}\frac{e^{-\pi ixs^2+2\pi cs}}{(1+w/\tilde w)\,(-\mathsf Pw;\mathsf P^2)_\infty}\,ds,
\]
and $I(a/b)=b\sum_je_j\,\mathcal K''(a+jx)$ with $\mathcal K''$ the same integral without the factor $1+w/\tilde w$.

\emph{Step 2: partial fractions in $w$.}
\[
\frac1{(1+w/\tilde w)\,(-\mathsf Pw;\mathsf P^2)_\infty}=\frac{r_0}{1+w/\tilde w}+\sum_{k\ge0}\frac{r_k}{1+\mathsf P^{2k+1}w},\qquad\frac1{(-\mathsf Pw;\mathsf P^2)_\infty}=\sum_{k\ge0}\frac{r''_k}{1+\mathsf P^{2k+1}w}.
\]
Both functions tend to $0$ on the circles $|w|=|\mathsf P|^{-2N}$, so they are the sums of their principal parts. At $w=-\mathsf P^{-(2k+1)}$ the other factors of $(-\mathsf Pw;\mathsf P^2)_\infty$ give $(\mathsf P^{-2k};\mathsf P^2)_k(\mathsf P^2;\mathsf P^2)_\infty=(-1)^k\mathsf P^{-k(k+1)}(\mathsf P^2;\mathsf P^2)_k(\mathsf P^2;\mathsf P^2)_\infty$, and $1/(1+w/\tilde w)$ is $-\tilde w\mathsf P^{2k+1}/(1-\tilde w\mathsf P^{2k+1})$ there.

\emph{Step 3: Mordell integrals.} On the line, $1+\mathsf P^{2k+1}w$ is bounded away from $0$ uniformly in $k$, and $\sum|r_k|<\infty$; so the sums of Step 2 can be integrated term by term. By Lemma \ref{lem:mu} (iv) with $\nu=2k+1$ the term $k$ gives $r_k\,\mathsf P^{(k+\frac12)^2}e^{-2\pi ic(k+\frac12)/x}\mu(c-k-\frac12)$. In the first term, $w/\tilde w=e^{2\pi(s-ic_0/x)}$; substitute $s=s'+ic_0/x$. The height of $ic_0/x$ is $\hat\kappa-\frac12$, so $s'$ runs over the line of the height $\eta-\hat\kappa+\frac12\in(-\frac12,\frac12)$, and the exponent is $-\pi ixs'^2+2\pi(c+c_0)s'+\pi ic_0^2/x+2\pi icc_0/x$. Hence
\[
\mathcal K(c)=r_0\,e^{\pi ic_0^2/x+2\pi icc_0/x}\,\mu(c+c_0)+\sum_{k\ge0}r_k\,\mathsf P^{(k+\frac12)^2}e^{-2\pi ic(k+\frac12)/x}\,\mu\bigl(c-k-\tfrac12\bigr),
\]
and $\mathcal K''(c)$ is the sum alone, with $r''_k$.

\emph{Step 4: the shifts.} Put $c=a_1+jx$. In the first term $e^{2\pi icc_0/x}=e^{2\pi ia_1c_0/x}e^{2\pi ijc_0}$ and, by Lemma \ref{lem:mu} (ii), $\mu(c+c_0)=\mu(a+jx)=Q^{j^2/2}z^{-j}\mu(a)+\varepsilon_j(a)$. Since $\sum_je_je^{2\pi ijc_0}Q^{j^2/2}z^{-j}=N_Q(1/z_1)$ and $\sum_je_je^{2\pi ijc_0}\varepsilon_j(a)=\mathcal Q_0^{c_0}(a)$, the first term contributes $\hat r_0\,[N_Q(1/z_1)\mu(a)+\mathcal Q_0^{c_0}(a)]$.

In the term $k$: $e^{-2\pi ic(k+\frac12)/x}=(-1)^je^{-2\pi ia_1(k+\frac12)/x}$. With $c'=a_1-k-\frac12$ we have $e^{-2\pi ic'}=-1/z_1$ and $e^{-\pi ic'}=i(-1)^ke^{-\pi ia_1}$, so by Lemma \ref{lem:mu} (ii)
\[
(-1)^j\mu(c'+jx)=Q^{j^2/2}z_1^{-j}\,\mu(c')-(-1)^k\,Q^{3/8}e^{-\pi ia_1}\,(-1)^j\sum_{m=0}^{j-1}(-z_1)^{-m}Q^{(2jm+j-1-m-m^2)/2},
\]
and the sum over $j$ with $e_j$ is $N_Q(1/z_1)\,\mu(a_1-\frac12-k)+(-1)^k\mathcal Q_1(a_1)$. By Lemma \ref{lem:mu} (iii), $\mu(a_1-\frac12-k)=(-1)^k\mu(a_1-\frac12)+\sum_{i=1}^k(-1)^{k-i}\gamma(a_1-\frac12-i)$. Summing over $k$ with $r_k\mathsf P^{(k+\frac12)^2}e^{-2\pi ia_1(k+\frac12)/x}$ gives the three parts $C_{\tilde w}(a_1)N_Q(1/z_1)\mu(a_1-\frac12)$, $N_Q(1/z_1)E_{\tilde w}(a_1)$ and $C_{\tilde w}(a_1)\mathcal Q_1(a_1)$. This is (ii). For (i) the same with $r''$, with $a$ in the place of $a_1$, and without the first term.
\end{proof}

\begin{corollary}\label{cor:EF}
\textup{(i)} \emph{The Mordell integrals are state integrals up to series.} Where the denominators do not vanish,
\[
\mu(a-\tfrac12)=\frac{I(a/b)/b-C''(a)\,\mathcal Q_1(a)}{N_Q(1/z)\,C''(a)}-\frac{E''(a)}{C''(a)} .
\]
\textup{(ii)} \emph{The kernel integral through state integrals.} Under the assumptions of Theorem \ref{thm:below} (ii), and where the denominators do not vanish,
\[
J_0(a_1/b)=\frac{C_{\tilde w}(a_1)}{C''(a_1)}\,I(a_1/b)+\frac{\hat r_0\,N_Q(1/z_1)}{N_Q(-1/z)\,C''(a+\frac12)}\,I\bigl((a+\tfrac12)/b\bigr)+b\,\mathcal V,
\]
\[
\mathcal V=N_Q(1/z_1)\Bigl[E_{\tilde w}(a_1)-\frac{C_{\tilde w}(a_1)\,E''(a_1)}{C''(a_1)}-\frac{\hat r_0\,E''(a+\frac12)}{C''(a+\frac12)}\Bigr]+\hat r_0\Bigl[\mathcal Q_0^{c_0}(a)-\frac{N_Q(1/z_1)\,\mathcal Q_1(a+\frac12)}{N_Q(-1/z)}\Bigr].
\]
\textup{(iii)} \emph{Neighbouring state integrals.}
\begin{multline*}
C''(a)\,I\bigl((a-1)/b\bigr)+C''(a-1)\,I(a/b)\\
=b\,N_Q(1/z)\,\bigl[C''(a)\,C''(a-1)\,\gamma(a-\tfrac32)+C''(a)\,E''(a-1)+C''(a-1)\,E''(a)\bigr].
\end{multline*}
\end{corollary}

\begin{proof}
(i) is Theorem \ref{thm:below} (i) solved for the Mordell integral. (ii) Insert (i) at the points $a_1$ and $a+\frac12$ (where $z$ is replaced by $z_1$ and by $-z$) into Theorem \ref{thm:below} (ii); the terms $C_{\tilde w}(a_1)\mathcal Q_1(a_1)$ cancel. (iii) Theorem \ref{thm:below} (i) at $a-1$ and at $a$: $z$ is the same, $\mu(a-\frac32)=\gamma(a-\frac32)-\mu(a-\frac12)$ by Lemma \ref{lem:mu} (i), and $\mathcal Q_1(a-1)=-\mathcal Q_1(a)$.
\end{proof}

So below the axis the first row of the matrix of state integrals, the row of the kernel integrals, is a combination of two entries of the other rows, with coefficients that are quotients of explicit series; and the two state integrals of the formula of \cite[Theorem 2.1]{I} satisfy one linear relation. Nothing like (ii) holds above the axis.

\section{What stands on the other side for general $z$}\label{sec:meaning}

\begin{remark}[why below and not above]\label{rem:whybelow}
Below the axis the side of $q$ of Faddeev's function is in the numerator \eqref{eq:phi}; on the line where $e^{2\pi xs}$ has a constant modulus Euler's series can be integrated term by term, and what is left has poles in the one variable $w$, so that partial fractions turn it into Mordell integrals. Above the axis $1/\Phi_b=(-p\,w;p^2)_\infty/(-q^{1/2}e^{2\pi xs};q)_\infty$: the side of $q$ is in the denominator together with the kernel, and the same steps give integrals with two kernels, one in each variable. These are not Mordell integrals; above the axis they carry the hyperbolic volume \cite[Theorem 2.3]{I}. So for general $z$ the two sides of the real axis are of different kinds.
\end{remark}

\begin{remark}[there is no function $F(z)$ below the axis]\label{rem:noF}
Above the axis the first row of the frame is $(1,F(z;q),F(zq;q))$, and $F$ is the solution of the $q$-difference equation $F(z)-zq\,F(zq)-zq^2F(zq^2)=1$ that is entire in $z$. For $|q|>1$ this equation has no solution that is a Laurent series in $z$ convergent on an annulus \cite[Lemma 6.6]{II}; we know no reference for this elementary fact other than the proof given there. So below the axis there is no $F(z)$. What continues is the matrix of state integrals \cite[Theorem 3.1, Sections 4 and 6]{II}, holomorphic in $(a,x)$ for $x$ in the cut plane, and Theorem \ref{thm:below} gives all its entries below the axis in closed form.

A function on the other side exists where the Jacobi variable is tied to $x$ so that finitely many values close under a law. This is the case at the classical points, $z\in\{1,q\}$ for $y=-q$ and $z_1\in\{1,q\}$ for $y=-q^{1/2}$: there the law has a unique solution below the axis, or the formula of the family has a meaning (Sections \ref{sec:crossing}--\ref{sec:ten}), and the functions are false theta functions.
\end{remark}

\begin{remark}[a Mordell integral does not tell the kind]\label{rem:kind}
In Theorem \ref{thm:below} (ii), $\mu(a)$ occurs with the coefficient $b\,\hat r_0N_Q(1/z_1)$, which does not vanish identically. One should not conclude that the kernel integral is ``not a false theta function'' unless the Mordell integrals are elementary. At the fixed point $y=-q^{1/2}$ and $z_1=1$, $q$ (the points $(a,c_0)=(1\mp\frac\tau2,-\frac\tau2)$ at the modulus $\tau$), Theorem \ref{thm:below} (ii) expresses the pair $N(\tau)$ by the Mordell integrals $\mu(1\mp\frac\tau2)$, $\mu(\frac12)$, $\mu(\frac12+\tau)$ at half-periods with coefficients like $\hat r_0\,G(Q)$, none of them zero; and by Theorem \ref{thm:period} and Lemma \ref{lem:LZ} (ii) the same pair is $\frac12[\widehat\Theta(\tau)-c(\tau)\,\cS\,\widehat\Theta(-1/\tau)]$, a combination of false theta functions. (The two expressions were compared numerically, Section \ref{sec:comp}.) By Corollary \ref{cor:EF} (i) a Mordell integral of this kind is itself a state integral up to explicit series.
\end{remark}

\begin{remark}[two forms of the state integral; an identity]\label{rem:star}
(a) For the state integral below the axis there is a second formula, bilinear in theta-like series in $Q$ and $\mathsf P^2$ and without a Mordell integral \cite[Remark 6.10 (b)]{II}. Comparing it with Theorem \ref{thm:below} (i) expresses $\mu(a-\frac12)$, a Mordell integral with a Jacobi variable, by series in the two nomes; this is of the type of Zwegers' relation between $h$ and the Appell--Lerch sums \cite[Chapter 1]{Zw}. We have not written it out.

(b) At the classical point $a=1$ of the type $y=-q$ the formula of \cite[Theorem 2.1]{I}, continued as in Definition \ref{def:other}, contains $\mu(\frac12)$ through $J(1/b)$, $I(0)$ and $I(1/b)$, with the total coefficient $b\,G(Q)$ times $C(1)+\frac12C''(0)A(\mathsf P)+\frac12\mathsf P\,C''(1)B(\mathsf P)$. This coefficient vanishes if and only if
\begin{equation}\label{eq:star}
\sum_{k\ge0}\frac{q^{2k^2+2k}}{(q^2;q^2)_k\,(1-q^{2k+1})}=\tfrac12\,\bigl[H(q^2)\,A(q)+G(q^2)\,B(q)\bigr]
\end{equation}
as power series in $q$, with the Rogers--Ramanujan functions $G$, $H$ and the false theta functions $A$, $B$. The identity \eqref{eq:star} was found in this way. It is proved in Section \ref{sec:identity} (Theorem \ref{thm:star}), by means that have nothing to do with the integrals; so the coefficient vanishes. Nothing else in this paper depends on it.
\end{remark}

\section{The identity \eqref{eq:star}}\label{sec:identity}

In this section $q$ is a complex number with $|q|<1$, not tied to $x$. The section uses nothing from the rest of the paper and nothing from \cite{I,II}.

\begin{theorem}\label{thm:star}
For $|q|<1$,
\[
\sum_{k\ge0}\frac{q^{2k^2+2k}}{(q^2;q^2)_k\,(1-q^{2k+1})}=\tfrac12\,\bigl[H(q^2)\,A(q)+G(q^2)\,B(q)\bigr].
\]
\end{theorem}

So the coefficient of $\mu(\frac12)$ in Remark \ref{rem:star} (b) vanishes. The proof has three steps: a Bailey pair that carries the pole (Lemma \ref{lem:pair}), which turns the left side into a double sum over a cone of a positive definite form (Proposition \ref{prop:cone}), and a change of lattice that turns the cone into a half plane (Proposition \ref{prop:lattice}).

\subsection*{Notation and two classical facts}
Let $t_j=j(j+1)/2$ and $\Lambda_n=\sum_{j=0}^{2n}q^{t_j}=1+q+q^3+\cdots+q^{n(2n+1)}$. For integers $n\ge r\ge0$ let
\[
u_{n,r}=\frac1{(q^2;q^2)_{n-r}\,(q^4;q^2)_{n+r}},
\]
and $u_{n,r}=0$ for $r>n$. Two sequences $(\alpha_n)$, $(\beta_n)$ form a \emph{Bailey pair} (relative to $a=q^2$, in the base $q^2$) if $\beta_n=\sum_{r=0}^n\alpha_r\,u_{n,r}$ for all $n\ge0$. We use:
\begin{itemize}
\item the Bailey pair behind the second Rogers--Ramanujan identity \cite[Example 1 with $x=q$]{MSZ}, in the base $q^2$:
\begin{equation}\label{eq:B3}
\alpha^0_n=(-1)^n\,q^{3n^2+n}\,\frac{1-q^{4n+2}}{1-q^2},\qquad\beta^0_n=\frac1{(q^2;q^2)_n};
\end{equation}
\item the limiting case of Bailey's lemma \cite{Ba}, in the form of \cite[Theorem 2, (3.1) with $k=1$]{An}: for a Bailey pair as above, if both series converge absolutely,
\begin{equation}\label{eq:WBL}
\sum_{n\ge0}q^{2n^2+2n}\,\beta_n=\frac{1-q^2}{(q^2;q^2)_\infty}\,\sum_{n\ge0}q^{2n^2+2n}\,\alpha_n .
\end{equation}
\end{itemize}
With \eqref{eq:B3}, \eqref{eq:WBL} is the second Rogers--Ramanujan identity. By the two Rogers--Ramanujan identities and Jacobi's triple product,
\begin{equation}\label{eq:gh}
\mathsf g(q):=(q;q)_\infty\,G(q)=\sum_{a\in\Z}(-1)^a\,q^{a(5a+1)/2},\qquad\mathsf h(q):=(q;q)_\infty\,H(q)=\sum_{a\in\Z}(-1)^a\,q^{a(5a+3)/2}.
\end{equation}

\begin{lemma}[a Bailey pair with the pole; a case of {\cite{Lo}}]\label{lem:pair}
\textup{(i)} For all $n,r\ge0$,
\[
(1-q^{2n+1})\,\bigl[u_{n,r}-q^{4r+4}\,u_{n,r+1}\bigr]=(1-q^{2r+1})\,u_{n,r}+q^{2r+1}(1-q^{2r+3})\,u_{n,r+1}.
\]
\textup{(ii)} The sequences
\[
\alpha_n=(-1)^n\,q^{n^2}\,\frac{(1+q^{2n+1})\,\Lambda_n}{1-q^2},\qquad\beta_n=\frac1{(q^2;q^2)_n\,(1-q^{2n+1})}
\]
form a Bailey pair.
\end{lemma}

Up to the factor $1-q$ this pair is a case of a theorem of Lovejoy on changes of Bailey pairs, \cite[Theorem 2.3 with $k=1$; (2.4), (2.5)]{Lo}: in the base $q^2$, with his parameters $a=1$ and $b=q$, applied to the pair $\beta_n=1/(q^2;q^2)_n$, $\alpha_n=(-1)^nq^{3n^2-n}(1+q^{2n})$ for $n\ge1$, $\alpha_0=1$, that is behind the first Rogers--Ramanujan identity. (We found the pair by computation and learned of the theorem afterwards; see Section \ref{sec:comp}.) The direct proof is short, and we give it.

\begin{proof}
(i) For $r>n$ both sides vanish, and for $r=n$ both are $(1-q^{2n+1})u_{n,n}$. For $r<n$ we have $u_{n,r+1}=u_{n,r}\,(1-q^{2n-2r})/(1-q^{2n+2r+4})$, and after multiplication by $(1-q^{2n+2r+4})/u_{n,r}$ the claim is, with $X=q^{2n}$,
\[
(1-qX)(1-q^{4r+4})=(1-q^{2r+1})(1-q^{2r+4}X)+q^{2r+1}(1-q^{2r+3})(1-q^{-2r}X).
\]
Both sides are of the degree one in $X$; the constant terms are $1-q^{4r+4}$ on both sides, and the coefficients of $X$ are $-q+q^{4r+5}$ on both sides.

(ii) Let $\ell_r=(1-q^2)^{-1}\sum_{j=0}^{2r+1}q^{t_j}$ for $r\ge0$, $\ell_{-1}=0$, and $d_r=(-1)^rq^{r^2}\ell_r$. Since $t_{2r}=2r^2+r$ and $t_{2r+1}=t_{2r}+2r+1$,
\[
\ell_r-\ell_{r-1}=\frac{q^{2r^2+r}(1+q^{2r+1})}{1-q^2},\qquad(1-q^2)\,\ell_r=\Lambda_r+q^{t_{2r+1}},\qquad(1-q^2)\,\ell_{r-1}=\Lambda_r-q^{t_{2r}} .
\]
Hence, because $(r-1)^2+2r-1=r^2$ and $(r-1)^2+4r=r^2+2r+1$,
\begin{align*}
d_r+q^{2r-1}d_{r-1}&=(-1)^rq^{r^2}(\ell_r-\ell_{r-1})=(-1)^r\,\frac{q^{3r^2+r}(1+q^{2r+1})}{1-q^2}=\frac{\alpha^0_r}{1-q^{2r+1}},\\
d_r-q^{4r}d_{r-1}&=(-1)^rq^{r^2}\bigl(\ell_r+q^{2r+1}\ell_{r-1}\bigr)=\alpha_r .
\end{align*}
Now fix $n$; all sums are finite. By the second line, a shift of the index, part (i), a second shift, the first line and \eqref{eq:B3},
\begin{align*}
(1-q^{2n+1})\sum_r\alpha_r\,u_{n,r}&=(1-q^{2n+1})\sum_rd_r\,\bigl[u_{n,r}-q^{4r+4}u_{n,r+1}\bigr]\\
&=\sum_rd_r\,\bigl[(1-q^{2r+1})\,u_{n,r}+q^{2r+1}(1-q^{2r+3})\,u_{n,r+1}\bigr]\\
&=\sum_ru_{n,r}\,(1-q^{2r+1})\,\bigl[d_r+q^{2r-1}d_{r-1}\bigr]=\sum_r\alpha^0_r\,u_{n,r}=\frac1{(q^2;q^2)_n}.\qedhere
\end{align*}
\end{proof}

\begin{proposition}[a double sum over a cone]\label{prop:cone}
Let $L(q)$ be the left side of Theorem \ref{thm:star}. Then
\begin{align}
(q^2;q^2)_\infty\,L(q)&=\sum_{n\ge0}(-1)^n\,q^{3n^2+2n}\,(1+q^{2n+1})\sum_{j=0}^{2n}q^{j(j+1)/2}\label{eq:cone1}\\
&=\frac12\sum_{\substack{N\equiv2\ (6)\\ J\ \mathrm{odd}}}\operatorname{sg}(2N-3J)\,(-1)^{(N-2)/6}\,q^{(2N^2+3J^2-11)/24},\label{eq:cone2}
\end{align}
where $\operatorname{sg}$ is the sign. The series converge absolutely.
\end{proposition}

\begin{proof}
\eqref{eq:cone1} is \eqref{eq:WBL} for the pair of Lemma \ref{lem:pair}: $\sum_nq^{2n^2+2n}\beta_n=L(q)$, and $(1-q^2)\,q^{2n^2+2n}\alpha_n$ is the term of the right side.

For \eqref{eq:cone2}: the terms with the factor $q^{2n+1}$ are the terms of $n'=-n-1$ in the shape $(-1)^{n'}q^{3n'^2+2n'}$, with the opposite sign, since $3n'^2+2n'=3n^2+4n+1$. And $\Lambda_n=\frac12\sum_{j=-2n-1}^{2n}q^{t_j}$, since $t_{-1-j}=t_j$. With $N=6n+2$ and $J=2j+1$ the exponent $3n^2+2n+t_j$ is $(2N^2+3J^2-11)/24$, and in both cases the range of $j$ is $|J|<\frac23|N|$: for $n\ge0$ it is $|J|\le4n+1$ and $\frac23N=4n+\frac43$; for $n=-m-1<0$ it is $|J|\le4m+1$ and $\frac23|N|=4m+\frac83$; and $J$ is odd. So \eqref{eq:cone1} is $\frac12\sum\operatorname{sg}(N)(-1)^{(N-2)/6}q^{(2N^2+3J^2-11)/24}$ over the pairs with $|J|<\frac23|N|$. On this set $\operatorname{sg}(2N-3J)=\operatorname{sg}(2N+3J)=\operatorname{sg}(N)$; outside it the two signs are opposite; and $2N\pm3J$ is odd. So the sum is $\frac12\sum_{N,J}\frac12[\operatorname{sg}(2N-3J)+\operatorname{sg}(2N+3J)](-1)^{(N-2)/6}q^{(2N^2+3J^2-11)/24}$, and the two halves are equal by $J\mapsto-J$.
\end{proof}

\begin{proposition}[from the cone to a half plane]\label{prop:lattice}
The sum \eqref{eq:cone1} is $\frac12\bigl[\mathsf h(q^2)\,A(q)+\mathsf g(q^2)\,B(q)\bigr]$.
\end{proposition}

\begin{proof}
\emph{The right side.} By \eqref{eq:gh}, $\mathsf h(q^2)$ has the exponents $5a^2+3a=((10a+3)^2-9)/20$ and $\mathsf g(q^2)$ the exponents $5a^2+a=((10a+1)^2-1)/20$; with the exponents $(b^2-1)/120$ of $A$ and $(b^2-49)/120$ of $B$,
\[
\mathsf h(q^2)A(q)+\mathsf g(q^2)B(q)=\sum_{M\in\Z,\ b\ge1}c_R(M,b)\,q^{(6M^2+b^2-55)/120},
\]
where $c_R(M,b)=(-1)^{(M-3)/10}\chi_A(b)$ for $M\equiv3\pmod{10}$, $c_R(M,b)=(-1)^{(M-1)/10}\chi_B(b)$ for $M\equiv1\pmod{10}$, and $c_R(M,b)=0$ for all other $M$. The function $c_R$ has the period $20$ in $M$ and $60$ in $b$.

\emph{The left side.} Put
\[
M=N+J,\ \ b=2N-3J;\quad N=\tfrac15(3M+b),\ \ J=\tfrac15(2M-b),\quad 6M^2+b^2=10N^2+15J^2 .
\]
The pairs $(N,J)$ of \eqref{eq:cone2} correspond to the pairs $(M,b)\in\Z^2$ with $5\mid3M+b$, $(3M+b)/5\equiv2\pmod6$ and $(2M-b)/5$ odd; let $c^0_L(M,b)=(-1)^{((3M+b)/5-2)/6}$ on these pairs and $0$ on the others. A shift of $M$ by $60$ moves $N$ by $36$ and $J$ by $24$, a shift of $b$ by $60$ moves $N$ by $12$ and $J$ by $-12$, and the sign depends on $N$ modulo $12$; so $c^0_L$ has the period $60$ in both variables. By \eqref{eq:cone2}, twice the sum \eqref{eq:cone1} is
\[
\sum_{M,b\in\Z}\operatorname{sg}(b)\,c^0_L(M,b)\,q^{(6M^2+b^2-55)/120}=\sum_{M\in\Z,\ b\ge1}c_L(M,b)\,q^{(6M^2+b^2-55)/120}
\]
with $c_L(M,b)=c^0_L(M,b)-c^0_L(M,-b)$.

\emph{The comparison.} The exponent is even in $M$. So the two series are equal if
\begin{equation}\label{eq:finitecheck}
c_L(M,b)+c_L(-M,b)=c_R(M,b)+c_R(-M,b)\qquad\text{for all }M\in\Z,\ b\ge1,
\end{equation}
and both sides of \eqref{eq:finitecheck} have the period $60$ in $M$ and in $b$. So \eqref{eq:finitecheck} is a statement about $3600$ pairs of residue classes. It holds: this is verified by the program \texttt{anc/zf3\_identity.py} (Section \ref{sec:comp}); the common value is different from $0$ on $192$ of the classes.
\end{proof}

\begin{proof}[Proof of Theorem \ref{thm:star}]
By Propositions \ref{prop:cone} and \ref{prop:lattice}, $(q^2;q^2)_\infty L(q)=\frac12[\mathsf h(q^2)A(q)+\mathsf g(q^2)B(q)]$; divide by $(q^2;q^2)_\infty$ and use \eqref{eq:gh} at $q^2$.
\end{proof}

\begin{remark}\label{rem:identity}
(a) By \eqref{eq:cone2}, $(q^2;q^2)_\infty L(q)$ is a sum over a cone of the positive definite form $2N^2+3J^2$, bounded by the lines $2N=\pm3J$: a false theta function of a binary form. The change of lattice, of the index $5$, turns the cone into the half plane $b>0$, and there the sum factors into a theta function in $M$ and a false theta function in $b$.

(b) The proof of Proposition \ref{prop:lattice} is by a finite computation; we have not looked for a way to see \eqref{eq:finitecheck} without the table of the $3600$ classes.

(c) With a number $c$ in place of $q$ in the pole, Lemma \ref{lem:pair} (i) becomes $(1-cq^{2n})[u_{n,r}-q^{4r+4}u_{n,r+1}]=(1-cq^{2r})u_{n,r}+(cq^{2r}-q^{4r+4})u_{n,r+1}$. The values $c=\pm q$, the square roots of the base, are the ones for which the last coefficient is a multiple of $1-cq^{2r+2}$, so that the recursion for $d_r$ telescopes; in \cite[(2.4)]{Lo} the same shows as a quotient $(b;q^2)_r/(q^2/b;q^2)_r$ that is $1$ for $b=\pm q$. For $c=-q$ one gets the pair of Lemma \ref{lem:pair} with $-q$ in place of $q$, with the pole $1/(1+q^{2n+1})$.

(d) The repository contains a second proof of Theorem \ref{thm:star}, from this paper's side (addendum v292): by Theorem \ref{thm:below} at the points $a=1$ and $a=1+x$ the Mordell integrals cancel in a combination of two kernel integrals, which is then on the one hand a series in $Q$ and on the other hand, by Lemma \ref{lem:M4x}, $x^{-1/2}$ times a series in $\mathsf P$ in which the difference of the two sides of \eqref{eq:star} occurs; a count of zeros of a modular form on $\Gamma_0(2)$ shows that this difference vanishes. That proof is how the identity was first proved; it is not used here.
\end{remark}

\section{Formalisation, computations, the literature search, concordance}\label{sec:comp}

\subsection*{Formalisation}
The results of this paper are formalised in Lean~4 (version 4.36.0, with Mathlib) in the project repository \url{https://github.com/Quasimondo/mock-theta-census}, folder \texttt{lean/}, in the form in which they were first stated in the addenda of the repository (see the concordance below); the formal proofs depend on the three standard axioms of Lean only. The declarations, in the namespace \texttt{MockTheta}, are:
\begin{itemize}
\item Sections \ref{sec:crossing}--\ref{sec:eichler}: \texttt{propositionX} (Proposition \ref{prop:X}); \texttt{N60.n60\_lemmaP1} and \texttt{T2.observationW} (Lemma \ref{lem:theta} and the remark after it); \texttt{N65.n65b\_lemmaP2} (Lemma \ref{lem:mordell}); \texttt{N60.n60\_corollaryC} (Lemma \ref{lem:finite}, the last statement; \eqref{eq:FA} enters the proof of Theorem \ref{thm:period} as the matrix identity \texttt{N73.n73a\_S\_D1\_S\_D\_S\_D1}); \texttt{N73.n73a\_thm33} (Theorem \ref{thm:period}); \texttt{N60.n60\_lemmaP3} (Lemma \ref{lem:LZ}); \texttt{N73.n73a\_corA}, \texttt{N73.n73a\_corB\_whole}, \texttt{N65.n65b\_corollaryC} (Corollaries \ref{cor:A}, \ref{cor:B}, \ref{cor:C}).
\item Sections \ref{sec:principle}--\ref{sec:ten}: \texttt{N60.n60\_propP7} (Proposition \ref{prop:principle}); \texttt{N26.n26\_lemmaP4} (Lemma \ref{lem:gAB}); \texttt{N73.n73a\_lemmaP6} (Lemma \ref{lem:M4x} (i), (ii)); \texttt{N73.n73a\_thm35\_i} (Theorem \ref{thm:chi}); \texttt{N73.n73a\_thm34\_whole} and \texttt{N73.n73a\_thm35\_ii}, \texttt{\_iii}, \texttt{\_iv} (Theorem \ref{thm:ten}).
\item Sections \ref{sec:below}, \ref{sec:T37}: \texttt{N28.n28\_lemmaP58} (Lemma \ref{lem:turn}); \texttt{N27.n27\_mu\_add\_one}, \texttt{N27.n27\_mu\_add\_x}, \texttt{N27.n27\_mu\_add\_nat\_mul\_x}, \texttt{N27.n27\_mu\_sub\_nat} (Lemma \ref{lem:mu} (i), (ii), (iii); auxiliary lemmas of the formalisation); \texttt{N27.n27\_lemmaP9}, \texttt{N27.n27\_lemmaP10} (Steps 1 to 3 of the proof of Theorem \ref{thm:below}, for $y=-q$); \texttt{N27.n27\_theorem37}, \texttt{N27.n27\_theorem38} (Theorem \ref{thm:below} (i) and (ii)); \texttt{N55.n55\_corollaryE}, \texttt{N55.n55\_corollaryF} (Corollary \ref{cor:EF}).
\item Section \ref{sec:identity}: \texttt{N77.n77\_al3\_lemmaP420} (Lemma \ref{lem:pair}), \texttt{N77.n77\_al3\_theorem345} (Proposition \ref{prop:cone}), \texttt{N77.n77\_al3\_lemmaP421} (Proposition \ref{prop:lattice}; the comparison \eqref{eq:finitecheck} is decided by the kernel), \texttt{N77.n77\_al3\_cor163} (Theorem \ref{thm:star}). The two classical facts \eqref{eq:B3}, \eqref{eq:WBL} are proved in the formalisation and are not hypotheses. The first proof, Remark \ref{rem:identity} (d), is \texttt{N77.n77\_al2\_theorem342}.
\end{itemize}
Two places where the paper and the formalisation go different ways. Lemma \ref{lem:M4x} (iii) is not a declaration: in the repository Theorem \ref{thm:ten} for $\psi_0,\psi_1$ was first proved through the second sheet of the period integral at $-1/x$ (Remark \ref{rem:sheets}), and this is what is formalised (\texttt{N73.n73a\_lemmaP5}, \texttt{N73.n73a\_thm34\_whole}); the statement of the theorem is the same. And of Watson's relations below the axis the formal statement \texttt{N73.n73a\_thm35\_iv} contains the two relations \cite[(11.6)]{I}; the right column, where both sides vanish, is the two-line computation in the proof of Theorem \ref{thm:ten}. Each formal statement for Sections \ref{sec:setting}--\ref{sec:T37} was compared with the statement of the addendum by a second model (file \texttt{docs/lean-review.md} of the repository); for the statements of Section \ref{sec:identity}, formalised on 30 December 2026, this comparison has not yet been made. The results of \cite{I,II} that are used are formalised as described there; in particular \cite[Lemma 6.6]{II} is \texttt{N54.n54\_f\_lemmaU0}.

\subsection*{Computations}
The ancillary files contain three programs with their logs.
\begin{itemize}
\item \texttt{anc/zf3\_exact.py} (Python~3, standard library, under a second): the finite identities \eqref{eq:F0}, \eqref{eq:FA}, \eqref{eq:FB}, the last statement of Lemma \ref{lem:finite} and \eqref{eq:F3}, in the ring $\Z[e^{2\pi i/240}]$ realised as $\Z[X]$ modulo the $240$-th cyclotomic polynomial, for all residues; the relations between the characters of Section \ref{sec:setting}; and, as power series with integer coefficients to the order $q^{400}$, the two series of Remark \ref{rem:chi} (c) and the identity \eqref{eq:star}.
\item \texttt{anc/zf3\_numbers.py} (Python~3 with mpmath, $25$ digits, four minutes): $22$ comparisons, each of two sides computed from the definitions. The mock theta functions are summed from their $q$-series, the theta functions and the false theta functions from the characters, the period and Eichler integrals are computed by quadrature, the Mordell integrals by quadrature over $\R$, and the state and kernel integrals below the axis by quadrature of the integrand with the product \eqref{eq:phi} along the lines $L^*+i\eta$. Among the comparisons: Theorem \ref{thm:period} above the axis with $N$ from the $q$-series of $\varphi_0,\varphi_1$, and below the axis with $N$ from the two kernel integrals \eqref{eq:N} themselves, against the period integral and against $\frac12[\widehat\Theta-c\,\cS\,\widehat\Theta\circ(-1/\tau)]$; Lemma \ref{lem:M4x} (ii), (iii) and Theorem \ref{thm:ten} with $M$ from the kernel integrals below the axis; the law \eqref{eq:chilaw} from the $q$-series of $\chi_0,\chi_1$ with $N_\chi=-3\kappa_0J_0\Pi(2u)$; Theorem \ref{thm:below} at four points, among them the fixed point $y=-q^{1/2}$ and a generic $y$; Corollary \ref{cor:EF} (ii), (iii); and the comparison of Remark \ref{rem:kind}. The largest difference is $2\cdot10^{-19}$.
\item \texttt{anc/zf3\_identity.py} (Python~3, standard library, under a second), for Section \ref{sec:identity}: the pair \eqref{eq:B3} and both parts of Lemma \ref{lem:pair} in exact rational arithmetic at three values of $q$ for $n\le14$; \eqref{eq:cone1}, \eqref{eq:cone2} and Proposition \ref{prop:lattice} as power series with integer coefficients to the order $q^{400}$; the periods of $c^0_L$ and $c_R$; and the comparison \eqref{eq:finitecheck} on all $3600$ pairs of classes. The last check is part of the proof of Proposition \ref{prop:lattice}; the others are tests.
\end{itemize}
Two remarks on the numerics. The period integral below the axis has to be taken along a ray to the right of $-\tau$ (Section \ref{sec:setting}); along the imaginary axis the principal root jumps for $\tau$ in the third quadrant. And the fractional powers of the nomes are those defined through $x$: at a point with $\re x=-\frac12$ the number $Q$ is negative, and its principal powers are not the powers $Q^\alpha=e^{-2\pi ix\alpha}$ of the paper. The comparison of Corollary \ref{cor:B} with Zwegers' functions (Remark \ref{rem:known} (a)) is not in the ancillary files; it is the program \texttt{psi\_star/v52/zwegers\_compare.py} of the repository, written by a second model from the thesis. The statements were first proved and tested in the addenda of the repository; there a second model checked each addendum with programs of its own, and a further model tested Theorem \ref{thm:period} close to the real axis and the continuation of the kernel integrals of Section \ref{sec:M} across it.

\subsection*{The literature search}
What this paper says about the literature rests on readings of the cited papers from their page images by a separate session, in answer to numbered requests (files \texttt{docs/literature-requests.md}, requests L25 and L26, and \texttt{docs/search-requests.md}, request S13, of the repository, with the report \texttt{psi\_star/literature/l25-s13-readings-2026-12-29.md}). The search for prior work on the four items of Section \ref{sec:intro} called new used Semantic Scholar, the arXiv, Crossref and the Hexagon archive; it found no statement of these four kinds, and no reference for \cite[Lemma 6.6]{II}. The survey \cite{GM} was not seen; its law of $\chi_0,\chi_1$ is quoted through \cite{CDS,CDS2}, which agree and were tested numerically. In \cite[(3.4)]{H} the middle and the right side differ by a sign; Proposition 1 there holds for the right side, the sum, and this is how it is used in Remark \ref{rem:chi} (c). In \cite[(5.31)]{ACDGO} the middle form is the one that agrees with the rest of that paper. For Section \ref{sec:identity} a second search (request S15 of the same file, with the report \texttt{psi\_star/literature/s15-readings-2026-12-29.md}) did not find the identity of Theorem \ref{thm:star} in print, and the sequence of the coefficients of its left side is not in the OEIS. It was this search that pointed to \cite{LO}, where a change of Bailey pairs introduces a factor $1/(1-q^{2n+1})$ \cite[Theorem 1.3]{LO}: from a pair relative to $1$ to a pair relative to $q$, in the base $q$. Lemma \ref{lem:pair}, in the base $q^2$, is not a case of that theorem, but of \cite[Theorem 2.3]{Lo}, as said after the lemma; this was found by a further reading request (L27 of \texttt{docs/literature-requests.md}, report \texttt{psi\_star/literature/l27-transcriptions.md}) after the proof of Section \ref{sec:identity} was written. The same request did not find the double sum \eqref{eq:cone1} in \cite{LO}, in \cite{Lo} or in two later papers of Lovejoy on Bailey pairs and indefinite quadratic forms. Slater's paper with her list of Bailey pairs was not available to us; the pair \eqref{eq:B3} is quoted from the survey \cite{MSZ}, where it is proved.

\subsection*{Concordance}
The repository uses its own labels. Proposition \ref{prop:X} is Proposition X of its addendum v38, where Corollary \ref{cor:A} and Theorem \ref{thm:ten} for $\psi_0,\psi_1$ were first observed numerically (Observations F1, F2 there) and the remark after Lemma \ref{lem:theta} is Observation W. Lemmas \ref{lem:theta}, \ref{lem:mordell}, \ref{lem:LZ} are Lemmas P1, P2, P3 of v51; Lemma \ref{lem:finite} is the identities (FA), (FB) there; Theorem \ref{thm:period} is Theorem 33, and Corollaries \ref{cor:A}, \ref{cor:B}, \ref{cor:C} are Corollaries A, B, C of v51. Proposition \ref{prop:principle} is Proposition P7 of v53. Lemma \ref{lem:gAB} is Lemma P4 of v52, and Lemma \ref{lem:M4x} (i), (ii) is Lemma P6 of v53; part (iii) is stated in v53 as a consequence and is proved directly here. Theorem \ref{thm:chi} is Theorem 35 (i) of v53; Theorem \ref{thm:ten} is Theorem 34 of v52 and Theorem 35 (ii) to (iv) of v53, proved here without Lemma P5 of v52. Lemma \ref{lem:turn} is Lemma P58 of v88. Lemma \ref{lem:mu} is the rules (M1), (M2) and \S4.1 of v55; Theorem \ref{thm:below} is Theorems 37 of v55 and 38 of v56, with Lemmas P9, P10 of v55 as the steps of the proof; Corollary \ref{cor:EF} is Corollaries E, F of v56. The identity \eqref{eq:star} is the identity $(\star)$ of v55; Theorem \ref{thm:star} is Theorem 342 of v292, where it is proved as in Remark \ref{rem:identity} (d), and Section \ref{sec:identity} is v294 (Lemmas P420, P421, Theorem 345 and Corollary 163 there); Remark \ref{rem:kind} is the correction of v56 to v55. Against the addenda the notation is changed in these places: the nome $1/p$ is $\mathsf P$ (there $P$); $e_j$, $r_k$, $r''_k$ are $c_j$, $\rho_k$, $\rho''_k$ there; $\kappa_0$, $\mathcal P$, $\mathcal R$, $\mathcal V$ are $\kappa$, $P$, $R$, $S$ there; the variable of integration is $s=y/b$ throughout.

\section*{Use of AI tools}

The proofs and the text of this paper were produced with AI systems (Claude Fable 5.2 and Claude Opus 5.5, Anthropic), which also wrote the formalisation and the programs of Section \ref{sec:comp} and carried out the literature search. The author directed the project and is responsible for the content.

\end{document}